%% file: modulus-v2.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Lower bounds for the variance of primes at individual moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\vp}{\varphi}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\wh}{\widehat}
\newcommand{\prim}{\varphi^*}
\newcommand{\EE}{\mathbb E_{q,\sigma}}
\DeclareMathOperator{\rad}{rad}
\begin{document}
\begin{center}
{\LARGE\bfseries Lower bounds for the variance of primes\\[3pt]
at individual moduli\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
How evenly can the primes up to $X$ occupy the reduced
residue classes of one large modulus $q$?
For fixed $0<\delta<1/3$ and every $X^{2/3+\delta}\le q\le X$,
we give a lower bound of
$X\log(q^{3/2}/X)-o_\delta(X\log X)$ for the sum of squared
deviations of the von Mangoldt sums from their actual mean.
This recovers the coefficient in the bounds of Friedlander
and Goldston and of Hooley without using the generalised
Riemann hypothesis. For $q\not\equiv2\bmod4$ in this range
the same bound holds for the mean square of the twisted sums
over primitive characters of either prescribed parity.

We test against a band of Ramanujan sums. A short character
sum over translates, combined with one factor of Vaughan's
identity, permits the band to reach nearly $\sqrt q$.
A mixed moment of order $8/7$ of the twisted prime sum
and the sum over translates controls the number of exceptions
below the two-thirds threshold. For every $\xi>0$ there exist $\eta,c>0$ such
that the variance is at least $cX\log X$ throughout
$X^{2/3-\eta}\le q\le X$ outside $O_\xi(X^\xi)$ exceptions.
More precisely, for prescribed $\eta\ge0$, $c>0$ with
$\eta+c<1/6$ we obtain $O_{\eta,c,\nu}(X^{12\eta+8c+\nu})$
exceptions for every $\nu>0$. This proof uses no hypothesis
on zeros.
For primes in a fixed interval $(X,X+Z]$, $Z\le X$, we
obtain a lower bound with leading term $Z\log(q/R)$ when
$RX^\delta\le q\le Z$, where $R=\max(X^{3/5},(XZ)^{1/3})$.
We also obtain lower bounds for fractional moments of the
twisted prime sums by evaluating higher moments of the test.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{variance}
\input{scale}
\input{split}
\input{vaughan}
\input{pairs}
\input{size}
\input{finish}
\input{exceptional}
\input{density}
\input{hybrid}
\input{intervals}
\input{fractional}
\input{euler}
\input{matching}
\input{references}

\end{document}

%% file: variance.tex
\section{How small can the variance be?}\label{sec:question}

Consider the primes up to $X$ in the reduced residue classes
modulo $q$. If $q$ is comparable to $X$, there are many more
reduced classes than primes, since
$\vp(q)\gg X/\log\log X$ and $\pi(X)\ll X/\log X$.
For $q$ close to $X^{3/4}$, however,
there is room for about $X^{1/4}$ integers in every class.
An elementary count leaves open the possibility of a remarkably
even distribution of primes. We shall prove that for every such
$q$ the sum of the squared discrepancies, with logarithmic prime
weights, is at least $(1/8-o(1))X\log X$.

Write $\Lambda$ for the von Mangoldt function and put
\[
  \psi(X;q,a)=\sum_{\substack{n\le X\\ n\equiv a\bmod q}}\Lambda(n),
  \qquad
  \psi_q(X)=\sum_{\substack{n\le X\\(n,q)=1}}\Lambda(n).
\]
Throughout the paper our variance is a sum, with no division by
$\vp(q)$, and we centre at the empirical mean. Thus
\begin{equation}\label{eq:defV}
  V(X,q)=\sum_{a\bmod q}^{*}
        \abs{\psi(X;q,a)-\frac{\psi_q(X)}{\vp(q)}}^2,
\end{equation}
where the star on a residue sum restricts it to the units.

\Needspace{6\baselineskip}
\begin{thm}\label{th:variance}
For each fixed $0<\delta<1/3$, uniformly for $X^{2/3+\delta}\le q\le X$,
\begin{equation}\label{eq:main}
     V(X,q)\ge X\log(q^{3/2}/X)-o_\delta(X\log X).
\end{equation}
The same bound holds with $X/\vp(q)$ as centre.
\end{thm}

For example, $\log(q^{3/2}/X)=(1/8+o(1))\log X$ when
$q=X^{3/4+o(1)}$. An asymptotic $X\log q$ in this range
would give $3/4$ in place of $1/8$. To compare centres, use
\[
  \sum_{a\bmod q}^*|\psi(X;q,a)-z|^2
       =V(X,q)+\vp(q)\abs{z-\frac{\psi_q(X)}{\vp(q)}}^2 .
\]
Indeed the deviations from the empirical mean sum to zero.
With $z=X/\vp(q)$, the last term is $|\psi_q(X)-X|^2/\vp(q)$.
The variance in \eqref{eq:main} measures variation between
classes even if all the classes share a bias.

\subsect{Two ways to see the issue}
Expanding the square in \eqref{eq:defV} gives the diagonal
$\sum_{n\le X,(n,q)=1}\Lambda(n)^2$, of order $X\log X$, and
the two further terms
\begin{equation}\label{eq:naive}
    2\sum_{1\le h<X/q}
       \sum_{\substack{n\le X-hq\\(n,q)=1}}\Lambda(n)\Lambda(n+hq)
         -\frac{\psi_q(X)^2}{\vp(q)}.
\end{equation}
At $q\asymp X^{3/4}$ the term subtracted is at least of order
$X^{5/4}$. Positivity of the pair counts is far from sufficient.
Instead we pair one copy of $\Lambda$ with an approximation to it.
The useful terms of that approximation are indexed by integers
between $X/q$ and $\sqrt q$. Each multiplicative interval in
this band contributes an amount proportional to its logarithmic
width. For $q=X^{3/4}$ the two ends of the band are
$X^{1/4}$ and $X^{3/8}$. Their exponents differ by $1/8$.
To turn this calculation into a bound we need to see how
much of the correlation with primes remains after summing
in residue classes, and what the approximation costs in
mean square.

For the other description take the multiplicative Fourier
transform in the residue classes. For a fixed complex function $f$
of bounded variation on $[0,2]$, extended by zero, set
\[
     A_\chi=A_\chi(f)=\sum_{n\ge1}\Lambda(n) f(n/X)\chi(n).
\]
With $f=\ind_{[0,1]}$, Parseval gives
\begin{equation}\label{eq:parseval}
   V(X,q)=\frac{1}{\vp(q)}
       \sum_{\substack{\chi\bmod q\\\chi\ne\chi_0}}|A_\chi|^2.
\end{equation}
Here $\chi_0$ is principal. We can retain just the characters
of conductor exactly $q$ and choose their parity. For
$\sigma\in\{1,-1\}$ write $\cF_{q,\sigma}$ for this family,
$m_{q,\sigma}$ for its cardinality and $\EE$ for its uniform
probability average. We use $\prim(q)$ for the total number of
primitive characters modulo $q$.

\Needspace{6\baselineskip}
\begin{thm}\label{th:conductor}
Under the hypotheses of Theorem~\ref{th:variance}, if
$q\not\equiv 2\bmod 4$, then for each sign and all sufficiently
large $X$,
\begin{equation}\label{eq:conductor}
   \EE |A_\chi(f)|^2
       \ge X\norm{f}_2^2\log(q^{3/2}/X)-o_{\delta,f}(X\log X).
\end{equation}
Here and below $\norm{f}_2$ uses Lebesgue measure on $\R$.
\end{thm}

Point values of $f$ at jumps are kept in every sum. The
approximation by smooth functions in Section~\ref{sec:finish}
will be used only in integrals.

The excluded moduli have no primitive characters.
For the remaining moduli $\prim(q)=q^{1-o(1)}$, but the ratio
$\prim(q)/\vp(q)$ need not stay bounded below. Keeping the
normalisation of each family will be important.

\subsect{The number of possible exceptions}
The lower endpoint $X/q$ will stay with us. We can move the
upper endpoint to almost $\sqrt X$ by allowing a short list
of exceptions. In the next result $L=\log X$ and
$\cQ=[Q,2Q]\cap[1,X]\cap\Z$.

\Needspace{16\baselineskip}
\begin{thm}\label{th:except}
Fix $\delta>0$ and $\eps>0$. Suppose
\[
 X^{1/2+\delta}\le Q\le X,\qquad
       (X/Q)X^\delta\le P\le X^{1/2-\delta}.
\]
Except for $O_{\eps,\delta,f}(P X^\eps)$ integers $q\in\cQ$,
\begin{align}
 V(X,q)&\ge X\big(\log(PQ/X)-\eps L\big),\label{eq:eV}\\
 \EE |A_\chi(f)|^2&\ge X\big(\norm f_2^2\log(PQ/X)-\eps L\big)
                   \quad(q\not\equiv 2\bmod4).\label{eq:eA}
\end{align}
For $P\le X^v$ with fixed $1/3\le v\le2/5$ the count is
also $O_{\eps,\delta,f,v}(X^{F(v)+\eps})$, where
\[
        F(v)=\max\{2v-1/2,4v-6/5\}.
\]
\end{thm}

The exponent $F(v)$ comes from a fixed four-thirds moment
in the \hyperref[sec:formal]{Lean development}. We give
two refinements. The first measures how far the upper end
of the band lies beyond $\sqrt Q$. The second depends
only on $v$.

\phantomsection\label{sec:joint}
\subsect{Two refinements of the exceptional count}
Under the hypotheses of Theorem~\ref{th:except}, for
every $\nu>0$ the two lower bounds hold on $Q\le q\le X$
outside a common set of size
\[
        \ll_{\delta,\eps,f,\nu}
                  X^\nu\min\left(P,\left(1+P^2/Q\right)^4\right).
\]
Here and below $\nu$ is independent of the loss $\eps L$
in the lower bounds. For example take $Q=X^{3/4}$ and
$P=X^{2/5}$. We obtain the coefficient $3/20-\eps$
in units of $X\log X$ for the variance outside
$O_{\eps,\nu}(X^{1/5+\nu})$ exceptions. Theorem~\ref{th:variance}
gives $1/8-o(1)$ for every modulus in the same range.
The formal proof using nonvanishing gives the first
power of $1+P^2/Q$. We give the comparison at the end
of Section~\ref{sec:density}.

For $P\le X^v$ with $1/3\le v\le2/5$, the exceptional
count is also $O_{\eps,\delta,f,v,\nu}(X^{G(v)+\nu})$, where
\[
 G(v)=\min\left\{12v-4,\,
            \max\left(6v-2,\frac v2,\min\left(9v-3,\frac{2v}3\right)\right)
                               \right\}.
\]
Indeed $P^2/Q\le P^3/X$ gives the branch $12v-4$.
It comes from the mixed moment of order $8/7$.
The other branches come from choosing the moment of
the prime sum according to the factors in a convolution
identity. Both refinements follow on the full range by
applying the dyadic estimates with $\nu/2$ and summing.
The width $\log(PQ/X)$ grows on the later blocks, and
$P^2/Q$ decreases.

For comparison, the zero density proof in the first
edition gives the exponent
\begin{equation}\label{eq:Ev}
 E(v)=\tfrac32v+\tau-1,\qquad
 \tau+\left(\frac{6(1-\tau)}{2-\tau}-\frac12\right)v=1,
                  \qquad 2/3\le\tau\le4/5.
\end{equation}
Section~\ref{sec:density} gives both arguments and proves
$G(v)\le F(v)\le E(v)$. For example, with $P=X^{7/20}$,
the three exponents $E,F,G$ are respectively
$(5+\sqrt{249})/80$, $1/5$ and $7/40$.

A small positive coefficient is already of interest near
the two-thirds threshold. Here the identity $G(1/3)=0$
allows for very few exceptions.

\Needspace{4\baselineskip}
\begin{cor}\label{cor:near}
For every $\xi>0$ there are $\eta,c>0$ such that
$V(X,q)\ge cX\log X$ for $X^{2/3-\eta}\le q\le X$, with at
most $O_\xi(X^\xi)$ exceptions.
\end{cor}

\begin{proof}
Choose $\eta>0$ so small that $v=1/3+2\eta<2/5$ and
$24\eta<\xi/2$. Apply the refinement with
$Q=X^{2/3-\eta}$, $P=X^v$, $\eps=\eta/2$, $\nu=\xi/2$
and $0<\delta<\min(\eta,1/2-v,1/6-\eta)$.
The width is $\eta L$, and $G(v)\le24\eta$ gives the result
with $c=\eta/2$.
\end{proof}

For prescribed $\eta\ge0$, $c>0$ with $\eta+c<1/6$,
the direct estimate gives an exceptional count
$O_{\eta,c,\nu}(X^{12\eta+8c+\nu})$. The corresponding
exponent with the extra prime sum estimate is
$3\eta+2c+\nu$.

\subsect{Two prescribed endpoints}
A related question is whether the fluctuations persist when
we subtract the counts at two nearby endpoints. For $0<Z\le X$
put
\[
  D_a=\sum_{\substack{X<n\le X+Z\\ n\equiv a\bmod q}}
                   \Lambda(n) f((n-X)/Z),\qquad
  \overline D=\frac1{\vp(q)}\sum_{a\bmod q}^* D_a .
\]
Here $f$ is a fixed function of bounded variation on $[0,1]$,
extended by zero. Write $D_\chi$ for the sum with the
congruence replaced by a factor $\chi(n)$.

\Needspace{9\baselineskip}
\begin{thm}\label{th:short}
Fix $\delta>0$. With $R=\max(X^{3/5},(XZ)^{1/3})$, for $R X^\delta\le q\le Z\le X$,
\begin{equation}\label{eq:short}
 \sum_{a\bmod q}^{*}|D_a-\overline D|^2
       \ge Z\left(\norm f_2^2\log(q/R)-o_{\delta,f}(L)\right).
\end{equation}
The same lower bound holds for $\EE |D_\chi|^2$ for
$q\not\equiv2\bmod4$, with either sign.
\end{thm}

For $Z=X^{4/5}$ both quantities defining $R$ equal $X^{3/5}$.
With $q=X^{5/8+o(1)}$ and $f=\ind_{[0,1]}$ we obtain
$(1/40-o(1))Z\log X$. This holds even though $q$ is below the
threshold of Theorem~\ref{th:variance}. A lower bound for
the difference of the two vectors of discrepancies does not
specify which endpoint has the larger norm.

\subsect{A lower moment}
A large mean square could come from a few very large character
sums. We obtain some control below the second moment. Put
$\alpha=\log q/L$. In the range of Theorem~\ref{th:conductor},
\begin{equation}\label{eq:fourthirds}
    \left(\EE|A_\chi|^{4/3}\right)^{3/4}\ge
     \sqrt{XL}\left(
     2^{-1/4}\sqrt{3\alpha/4-1/2}\,\norm f_2-o_{\delta,f}(1)
                  \right).
\end{equation}
Theorem~\ref{th:frac} gives other exponents. The proof uses
a fourth moment of the approximation. We have no corresponding
fourth moment upper bound here for $A_\chi$.

These results describe a source of cancellation required in
questions on the distribution of primes. For instance, the
Elliott--Halberstam conjecture concerns an upper bound on the
sum over $q\le X^{1-\delta}$ of the largest error in a reduced
class. The error for one class involves a signed sum of the
$A_\chi$ against character values. Our lower bounds do not give
the cancellation between characters needed to control that sum.

At $Q=X^{3/4}$ one can see the distinction with just one
residue. For a fixed nonzero integer $a$, Karalis and Cleveland
\cite[Theorem~1.1]{KC} obtain $\pi(X;q,a)\sim\pi(X)/\vp(q)$
for almost all $Q<q\le 2Q$ coprime to $a$.
For moments with a maximum over the endpoint see
\cite[Theorem~1.2]{QuotientLaw}. In the same range any one
class contributes $O(X^{1/2}\log^2 X)$ to \eqref{eq:defV}
by counting integers. The lower bound of order $X\log X$
therefore persists after deleting any fixed number of classes.

\subsect{Earlier work}
Friedlander and Goldston \cite{FG96} gave a lower bound with
leading coefficient $1/2$ in units of $X\log q$ throughout
$X/(\log X)^A<q\le X$ for each fixed $A$.
Hooley \cite{H12} extended this to $X\exp(-c\sqrt{\log X})<q\le X$
for some $c>0$. Knafo \cite{Knafo} studied effectivity in that
range. The bound using the generalised Riemann hypothesis
(GRH) in Friedlander and Goldston \cite{FG99} and
Hooley \cite{H12} has coefficient $3/2-1/\alpha$ in units
of $X\log q$, up to an arbitrarily small loss, for
$\alpha\ge 2/3+\delta$. See in particular
Fiorilli \cite[(5)]{Fiorilli} for this formulation.
The leading term agrees with Theorem~\ref{th:variance} since
$(3/2-1/\alpha)\log q=\log(q^{3/2}/X)$.

Two conventions matter in this comparison. In passing
from sums over primes with weight $\log p$ to sums with
$\Lambda$, the change in the Euclidean norm of the
discrepancies is $O(\sqrt X)$, uniformly in $q$. Indeed
the total weight of the squares is $O(\sqrt X)$ by
Chebyshev's bound, and the higher powers contribute
$O(X^{1/3}\log X)$. This also works after subtracting the
empirical mean, since centring is an orthogonal projection. For the change
of centre the identity after Theorem~\ref{th:variance}
applies. Under GRH the norm of the constant shift is
$O(\sqrt X\log^2 X/\sqrt{\vp(q)})$ in this range by the
usual explicit formula and \eqref{eq:powers}.
Our argument gives the lower bound directly at the
empirical centre without a hypothesis on zeros. It also
gives the bound in the two families of Theorem~\ref{th:conductor}.

There is more room if one sums over all moduli up to $Q$.
For instance Harper and Soundararajan \cite[Theorem 1]{HS}
obtain a leading lower bound arbitrarily close to
$QX\log(Q^2/X)$ in a fixed power range above $\sqrt X$.
The coefficient of $\log(Q/\sqrt X)$ here is twice the one
available by taking $P$ close to $\sqrt X$ in
\eqref{eq:eV}. A lower bound for a sum need not hold term by
term, even after discarding a small exceptional set.
For the study of moments of the error in an asymptotic formula
over $q$, see Vaughan \cite{VaughanVariance,VaughanSurvey}.
For the importance of the range of $q$ in proposed upper bounds,
see Fiorilli and Martin \cite{FM} and Hayani \cite{Hayani}.

For intervals of length $Z$, Goldston and Y{\i}ld{\i}r{\i}m
\cite{GY} study a variance averaged over the starting point.
Languasco, Perelli and Zaccagnini \cite{LPZ} and Harman
\cite{Harman} study Montgomery--Hooley estimates summed over
moduli. In Theorem~\ref{th:short} the origin, the length and
the modulus are all fixed.

Moments over classes, moments over the height of the endpoint
and moments over characters measure different features of
the prime sums. De la Bret\`eche and Fiorilli \cite{BF} study
moments over classes at a fixed modulus with a further average
in the logarithm of the endpoint. Leung \cite{Leung} studies
moments over classes under uniform prime tuple hypotheses.
Our fractional moments are over characters at one fixed pair
$(X,q)$.

\subsect{Organisation}
Section~\ref{sec:scale} introduces the test on a single prime
and gives the two estimates that imply the variance bound.
Sections~\ref{sec:split}--\ref{sec:pairs} prove the estimate
involving the primes. The proof of the second estimate, in
Section~\ref{sec:size}, takes account of all common factors
with $q$. Section~\ref{sec:finish} completes the individual
bounds. Sections~\ref{sec:exceptions} and~\ref{sec:density}
estimate the exceptional set. The direct argument in
Section~\ref{sec:density} uses two polynomial estimates
proved at the start of Section~\ref{sec:hybrid}.
Sections~\ref{sec:hybrid} and~\ref{sec:intervals} treat short
intervals. The last three sections
are devoted to the fractional moments.

%% file: scale.tex
\section{Choosing the band of Ramanujan sums}\label{sec:scale}

Let $e(x)=\exp(2\pi i x)$ and
$c_\ell(n)=\sum_{b\bmod\ell}^* e(bn/\ell)$.
For a prime $p$,
\[
       -\frac{c_p(n)}{p-1}
        =\begin{cases}
           1/(p-1)&p\nmid n,\\
           -1&p\mid n .
          \end{cases}
\]
This test has mean zero on the integers modulo $p$ and a
positive value at every prime other than $p$. To see what
happens when the test is added over a class modulo $q$, assume
$p\nmid q$. The integers $n,n+q,\dots,n+(p-1)q$ give one
complete period. If $p$ is far smaller than $X/q$, many periods
fit inside a class. A smooth cutoff then removes almost all the
signal from this test.

For $p>X/q$ the sum over a class need not average out.
Even then a single prime test gives very little. Its mean square
over its period is $1/(p-1)$, just the value on the primes other
than $p$. Multiplying these tests gives
$\mu(\ell)c_\ell(n)/\vp(\ell)$ for squarefree $\ell$.
Both the mean square and the value on primes not dividing
$\ell$ are now $1/\vp(\ell)$. Summing over squarefree
$\ell$ yields a logarithm. This is the familiar Selberg
sieve approximation, taken in a band. In the notation of
Walker \cite[(1.1)--(1.2)]{Walker}, the sharp band is the
difference of two of his weights. We shall need its correlation
with primes \emph{after} projecting onto a family of characters.
Orthogonality of the different periods on the integers would not
by itself compute this correlation.

\subsect{The mixed estimate}
Let $\Phi\in C_c^\infty(0,2)$, put $Y=X/q$ and define
\begin{equation}\label{eq:defB}
  A(n)=\Lambda(n) f(n/X),\qquad
  B(m)=\Phi(m/X)\sum_{P_0\le\ell\le P} b_\ell c_\ell(m),
   \qquad B_\chi=\sum_{m\ge1} B(m)\chi(m).
\end{equation}
Assume $b_\ell$ is supported on squarefree integers and
$|b_\ell|\le L^3/\ell$. For $m\le 2X$,
\begin{equation}\label{eq:Bbound}
 |B(m)|\ll_\Phi L^3\sum_{\ell\le P}\frac{(m,\ell)}{\ell}
       \ll_\Phi L^4 \tau_0(m)\le X^{o(1)},
\end{equation}
where $\tau_0(m)$ counts divisors. We write $X^{o(1)}$ for losses
bounded by $O_\eps(X^\eps)$ for every $\eps>0$, uniformly in
all auxiliary integers of polynomial size in $X$. All smooth
weights in a statement are fixed unless specified otherwise.

\Needspace{8\baselineskip}
\begin{prop}\label{pr:mixed}
Let $q\le X$, $\lambda>0$ fixed, and
\begin{equation}\label{eq:band}
             Y X^\lambda\le P_0\le P\le\sqrt q\,X^{-\lambda}.
\end{equation}
There is $\kappa>0$ depending only on $\lambda$ such that
\begin{equation}\label{eq:mixed}
 \frac1q\sum_{\chi\in\cF_{q,\sigma}} A_\chi\overline{B_\chi}
  =\frac{m_{q,\sigma}}q \sum_n A(n)\overline{B(n)}
                        + O_{f,\Phi,\lambda}(X^{1-\kappa}).
\end{equation}
\end{prop}

The condition $P_0\le P$ in \eqref{eq:band} implies
$q\ge X^{2/3+4\lambda/3}$. The proposition is uniform in
all the indicated coefficients, including those depending on
$q$. One can equivalently replace $m_{q,\sigma}$ in the main
term by $\prim(q)/2$, by \eqref{eq:parity} below.

\subsect{The cost of the test}
For a closed interval $I=[P_0,P]$ use the particular coefficients
\begin{equation}\label{eq:sharp}
       b_\ell=\frac{\mu(\ell)}{\vp(\ell)}\ind_{\ell\in I},
       \qquad H_I=\sum_{\ell\in I}\frac{\mu^2(\ell)}{\vp(\ell)}
             =\log(P/P_0)+O(1).
\end{equation}
Indeed, the Dirichlet series of $\mu^2(\ell)/\vp(\ell)$ is
$\zeta(1+s)$ times the product of
$(1+p^{-s}/(p-1))(1-p^{-1-s})$. The latter product is
absolutely convergent for $\Re s>-1/2$ and has value one at
zero. Convolution with $1/n$ now proves the estimate.

Here is the finite calculation behind this argument. Write
$h(t)=\sum_{m\le t}1/m$, with an empty sum for $t<1$.
For $x\ge1$,
\[
 \sum_{\ell\le x}\frac{\mu^2(\ell)}{\vp(\ell)}
  =\sum_{d\le x}\frac{\mu^2(d)}{d\vp(d)}
                     \sum_{k\mid d}\mu(k)h(x/(dk)).
\]
To check the coefficient of $\ell=dkm$, multiply it by $\ell$.
At each $p\mid\ell$ the resulting local factor is
$1+(1-p\ind_{p^2\mid\ell})/(p-1)$, as required.
Replacing $h(x/(dk))$ by $\log x$ leaves only $d=1$.
The total error is bounded by a constant times
$\sum_d\tau_0(d)^2(1+\log d)/d^2$ since $k\le d$.
This gives \eqref{eq:sharp} on subtracting at the endpoints
and including a possible term at $P_0$.

The elementary bound $\ell/\vp(\ell)\ll\log(2\ell)$ suffices
for admissibility.

\Needspace{6\baselineskip}
\begin{prop}\label{pr:size}
Suppose $q\le X$, $q\not\equiv 2\bmod4$, and
\begin{equation}\label{eq:sizeband}
              Y X^\lambda\le P_0\le P\le\sqrt X\,X^{-\lambda}.
\end{equation}
For the test \eqref{eq:sharp},
\begin{equation}\label{eq:cost}
       \EE |B_\chi|^2\le X H_I\norm{\Phi}_2^2+o_{\lambda,\Phi}(XL).
\end{equation}
\end{prop}

The wider band here explains why the upper endpoint
$\sqrt X$ occurs in Theorem~\ref{th:except}. In the narrower
band \eqref{eq:band}, the prime number theorem gives
\begin{equation}\label{eq:signal}
      \sum_n A(n)\overline{B(n)}
       = X H_I\int_\R f(u)\overline{\Phi(u)}\dd u+o_{f,\Phi}(XL).
\end{equation}
Indeed, every prime on the support of $\Phi(n/X)$ exceeds $P$
for large $X$, and the proper prime powers contribute
$O(X^{1/2+o(1)})$ by \eqref{eq:Bbound}. The same argument
works throughout \eqref{eq:sizeband}. By Cauchy's inequality
the square of the signal divided by the cost gives a lower
bound on $\EE |A_\chi|^2$. The next task is to check that the
signal survives projection, including the loss from passing to
primitive characters.

%% file: split.tex
\section{Expanding a translate in characters}\label{sec:split}

We begin the proof of Proposition~\ref{pr:mixed}. The two
places at which a modulus enters are quite different.
Orthogonality modulo a divisor of $q$ indexes translates.
The expansion of a Ramanujan sum on one translate then
produces characters with new conductors. We shall apply a
large sieve to this second family, keeping $q$ fixed.

\subsect{The equation of a translate}
For $(mn,q)=1$, primitive orthogonality and the parity projection
give
\begin{equation}\label{eq:orth}
  \sum_{\chi\in\cF_{q,\sigma}}\chi(n)\overline{\chi(m)}
    =\frac12\sum_{dr=q}\mu(d)\vp(r)
         \big(\ind_{m\equiv n\bmod r}
                  +\sigma\ind_{m\equiv -n\bmod r}\big).
\end{equation}
This follows by summing first over all characters modulo each
divisor and inverting over the conductor. In particular
\begin{equation}\label{eq:parity}
   m_{q,\sigma}=\tfrac12\prim(q)+O(1),\qquad
   \prim(q)=\sum_{dr=q}\mu(d)\vp(r).
\end{equation}
Indeed, only $r\mid 2$ enters the error, which is exactly
$\tfrac12\sigma\sum_{r\mid(q,2)}\mu(q/r)$.
The values of $\prim$ at $p$ and $p^j$, $j\ge2$, are $p-2$
and $\vp(p^j)(1-1/p)$. Hence $\prim(q)=0$ for
$q\equiv2\bmod4$. Otherwise each local factor at $p^j\Vert q$
is at least $p^j/(j+1)^2$, so $\prim(q)\ge q/\tau_0(q)^2$.
In particular, division by $m_{q,\sigma}/q$ costs at most
$4\tau_0(q)^2$ for all sufficiently large eligible $q$.

In \eqref{eq:orth} write $m=\epsilon n+kr$, where
$\epsilon\in\{1,-1\}$. The term $k=0$ occurs for $\epsilon=1$.
It has coefficient $\prim(q)/(2q)$. Replacing this by
$m_{q,\sigma}/q$ costs $O(Y X^{o(1)})$ by
\eqref{eq:parity} and \eqref{eq:Bbound}, since the unnormalised
diagonal is $O(X^{1+o(1)})$. Restoring $n$ with $(n,q)>1$
on this diagonal costs $O(X^{o(1)})$ by the elementary bound
\begin{equation}\label{eq:powers}
            \sum_{\substack{n\le 2X\\ (n,c)>1}}\Lambda(n)
                    \ll \log(2c)L \qquad(c\ge1).
\end{equation}
For $k\ne0$ we have $0<|k|\le 4Yd$ and the coefficient
$\vp(r)/q$ is at most $1/d$. Work with a fixed squarefree
$d$ dividing $q$.

We may require $(n,\ell q)=1$ when treating $c_\ell(m)$.
The total cost in \eqref{eq:mixed} is at most
\begin{equation}\label{eq:remove}
                 YP X^{o(1)} ,
\end{equation}
by \eqref{eq:powers}, since $|b_\ell c_\ell(m)|\le L^3$.
For $(n,q)=1$ the condition $(m,r)=1$ is automatic.
Expand $\ind_{(m,d)=1}=\sum_{e\mid d}\mu(e)\ind_{e\mid m}$.
Terms with $(e,r)>1$ vanish. Fix $e$ and write
\[
        u=(\ell,e),\qquad \ell=u v,\qquad (v,e)=1 .
\]
On $e\mid m$ the factor $c_u(m)$ equals $\vp(u)$.
The two remaining expansions are
\begin{align}
  \ind_{e\mid \epsilon n+kr}
       &=\frac1{\vp(e)}\sum_{\psi\bmod e}
                       \psi(\epsilon n)\overline{\psi(-kr)},
                                      \label{eq:unit}\\
  c_v(\epsilon n+kr)&=
       \sum_{st=v}\frac{s}{\vp(s)}
        \frac{\mu(t)c_t(kr)}{\vp(t)}
          \sum_{\chi\bmod s}^{*}
                        \chi(\epsilon n)\overline{\chi(-kr)} .
                                      \label{eq:ram}
\end{align}
A star on a character sum always means primitive, and the
character of conductor one is included. To prove
\eqref{eq:ram}, take $v=p$ prime. When $p\mid kr$ the answer
is $-1$ and the term $s=p$ vanishes. Otherwise the constant
term is $1/(p-1)$, and the characters of conductor $p$
contribute
\[
 \frac p{p-1}
        \big((p-1)\ind_{\epsilon n\equiv-kr\bmod p}-1\big).
\]
Their sum is the required Ramanujan sum. Multiplication over
the primes proves the identity.

The total absolute weight in these expansions, before
multiplication by $b_\ell$, is at most $\ell X^{o(1)}$.
Indeed \eqref{eq:unit} costs at most one, the factor for $u$
is at most $u$, and \eqref{eq:ram} costs $O(p)$ per prime.
Thus when we extend an $n$-sum back to all $n$, even after
passing to inducing characters, \eqref{eq:remove} still bounds
the cost. In \eqref{eq:band}, for example,
$YP\le P^2X^{-\lambda}\le X^{1-3\lambda}$.
The same reasoning applies to \eqref{eq:sizeband}.

\subsect{Separating the variables}
After inserting a smooth cutoff in $k/(Yd)$ equal to one on
$[-4,4]$, Fourier inversion of
$\overline{\Phi(\epsilon n/X+k/(Yd))}$ separates the weights.
We write them as $f_1(n/X)$ and $W(k/(Yd))$. Here $f_1$ has
bounded variation and $W$ is smooth with support in a fixed
compact interval of $\R$. We initially allow polynomial losses
in the Fourier variable, coming from a fixed number of
derivatives and the variation norm. The transform of $\Phi$
decays faster than any power, so all these estimates can be
integrated.

Fix $d,e,u$ as above. The coefficient for $s,t,\chi,\psi$
in \eqref{eq:unit}--\eqref{eq:ram}, including the weight in
\eqref{eq:mixed}, has absolute value at most
\begin{equation}\label{eq:coeff}
                 \frac{X^{o(1)}}{d\,\vp(e)\,s t}
\end{equation}
apart from $c_t(kr)/\vp(t)$, which we keep in the $k$-sum.
The character on $n$ is $\chi\psi$ and that on $k$ is its
conjugate. The remaining character values have modulus at
most one. Divide $s,t$ into intervals $S\le s<2S$,
$T\le t<2T$ starting at one. Thus $uST\gg Y X^\lambda$.

\subsect{Two bounds for the translates}
First,
\begin{equation}\label{eq:countk}
   \sum_{0<|k|\ll Yd}\frac{|c_t(kr)|}{\vp(t)}
                 \ll X^{o(1)}Yd\,\frac{(r,t)}t .
\end{equation}
In fact $|c_t(kr)|\le(t,kr)$ and the number of nonzero $k$
with $b\mid kr$ in this interval is $O(Yd(b,r)/b)$.
Sum over $b\mid t$ and use $t/\vp(t)\le X^{o(1)}$.
For the principal character, $s=1$ and $\psi=\psi_0$,
\eqref{eq:coeff} and $\sum_{t\asymp T}(r,t)\ll T \tau_0(r)$
give a total contribution
\[
       \ll X^{1+o(1)}\frac{Y}{T\vp(e)}
          \ll X^{1-\lambda+o(1)}
\]
because $u\mid e$. For all the characters together, when
$S<X^{\lambda/8}$ and $d\le X^{\lambda/2}$ the same argument
gives
\[
       \ll X^{1+o(1)} S Y/T
          \ll X^{1-\lambda+o(1)} S^2 u
          \le X^{1-\lambda/4+o(1)} .
\]

Second, for nonprincipal $\chi\psi$ one can bound the weighted
$k$-sum by $X^{o(1)}\sqrt{s e}$. Expand
\begin{equation}\label{eq:divk}
     \frac{c_t(kr)}{\vp(t)}
          =\sum_{b\mid t}\frac{b\mu(t/b)}{\vp(t)}
                                  \ind_{b/(b,r)\mid k}.
\end{equation}
Each coefficient is $X^{o(1)}$. If $\psi$ has conductor $a\mid e$,
impose the extra coprimality with $e$ by inclusion and exclusion
and replace $\chi\psi$ by its inducing primitive character
$\omega$ of conductor $s a$. On each resulting progression
$g\mid k$ we pull out $\overline{\omega(g)}$. The remaining sum is
\begin{equation}\label{eq:K}
       K_\omega=\sum_{j\in\Z}\overline{\omega(j)} W(j/H),
           \qquad H=Yd/g.
\end{equation}
Its zero term vanishes. The asserted bound follows from
P\'olya--Vinogradov and partial summation, or by expanding a
primitive character in additive characters and bounding a
geometric progression at frequency $b/(sa)$ by
$O(sa/\min(b,sa-b))$, with Gauss factor $(sa)^{-1/2}$.

For $S<X^{\lambda/8}$ and $d>X^{\lambda/2}$ this gives
\[
         \ll X^{1+o(1)}\frac{S\sqrt{S e}}d
           \le X^{1+o(1)} S\sqrt{S/d}
           \le X^{1-\lambda/16+o(1)}.
\]
The factor $S$ outside the square root counts the possible
values of $s$ after the number of characters has cancelled
the $1/s$ in \eqref{eq:coeff}. This completes the treatment
of the small conductors.

%% file: vaughan.tex
\section{A large sieve with a fixed factor}\label{sec:vaughan}

We are left with $S\ge X^{\lambda/8}$. Fix $d,e,u,t$ and
the progression data in \eqref{eq:divk}--\eqref{eq:K}.
Also fix $a\mid e$. For each $s$ with $(s,e)=1$, the pair
consisting of a primitive $\chi\bmod s$ and a $\psi\bmod e$
of conductor $a$ is recovered uniquely from $\omega\bmod sa$
by the Chinese remainder theorem. Write $\cF$ for the resulting
family, treating all remaining support conditions on $s$ as
restrictions on the family. We have
\[
           |\cF|\ll S^2e,\qquad V_0=S\sqrt e.
\]
We use the letter $V_0$ for the square root of the spacing
parameter, independently of the variance $V(X,q)$.

\Needspace{6\baselineskip}
\begin{lem}\label{lem:sieve}
For any coefficients supported in an interval of length $M\ge1$,
\begin{equation}\label{eq:ls}
  \sum_{\omega\in\cF}\abs{\sum_m z_m\omega(m)}^2
       \ll (M+V_0^2)\sum_m|z_m|^2 .
\end{equation}
The same bound holds for the adjoint operator.
\end{lem}

\begin{proof}
The reduced fractions with denominators $s a$ in this family
are separated on $\R/\Z$ by at least $1/(4S^2a)$.
Indeed the cross difference of the numerators after multiplication
by the two denominators is divisible by $a$. Expand a primitive
character modulo $s a$ by its Gauss sum. After squaring, enlarge
the sum of the resulting squares to all characters modulo $s a$,
keeping the normalising factor $1/(sa)$. Orthogonality leaves
the sum of squared additive polynomials at these fractions
with weight $\vp(sa)/(sa)\le1$. We recall a short proof of the form of the additive large
sieve needed here, for which the sharp constant of
\cite{MVLarge} is unnecessary. Shift the coefficient indices
so the polynomial $P(x)$ has frequencies in $[0,M]$, which
does not change its modulus. At each sample point, bound
$|P|^2$ by its average on a centred interval of length
$\Delta=1/(4S^2a)$ plus the integral of $2|P P'|$ there.
The intervals are disjoint up to endpoints. Cauchy and
Parseval bound the sum by
$(\Delta^{-1}+4\pi M)\sum_m|z_m|^2$. This gives
\eqref{eq:ls} since $a\le e$. Duality gives the second assertion.
\end{proof}

If the fixed factor were ignored, the spacing term in
\eqref{eq:ls} could be as large as $S^2a^2$. The loss matters
when $a$ is comparable with $d$.

It is enough to prove a power saving over $X$ for
\begin{equation}\label{eq:task}
     \frac{1}{Sde}\sum_{\omega\in\cF}
                |A_\omega(f_1)|\,|K_\omega|.
\end{equation}
Indeed, $e/\vp(e)\le X^{o(1)}$, the sum of $1/t$ over a dyadic
block is bounded and \eqref{eq:divk} has only $X^{o(1)}$
divisors for each $t$. All other divisor choices have the same
bound. We have restored the omitted terms in $A_\omega(f_1)$
at the cost \eqref{eq:remove}. In \eqref{eq:task} we can
apply estimates valid for the enlarged families and for any
$H\ll Yd$ coming from \eqref{eq:K}.

\subsect{Splitting the prime sum}
The convolution identity of Vaughan is particularly convenient
with both cutoffs equal to $Z=X^{1/3}$. Denote restriction
of a sequence to integers at most $Z$ by a subscript
$\le Z$ and the complementary restriction by $>Z$. We use
\begin{equation}\label{eq:vaughan}
 \Lambda=\Lambda_{\le Z}+\mu_{\le Z}*\log
        -\mu_{\le Z}*\Lambda_{\le Z}*\ind
        +\mu_{>Z}*\Lambda_{>Z}*\ind ,
\end{equation}
where $\ind$ is the constant sequence one and $*$ is Dirichlet
convolution. To check the identity use
$\log=\Lambda*\ind$ and $\mu*\ind=\ind_{\{1\}}$.

We use dyadic ranges $m\asymp M$, $n\asymp N$ with
$MN\ll X$. The resulting sums have two forms.
\begin{itemize}
\item In Type I the first variable has length $M\ll X^{1/3}$,
with coefficients of size $X^{o(1)}$. The other variable carries
$1$ or $\log n$. One may keep the cutoff $f_1(mn/X)$ during
partial summation in $n$.
\item In Type II the coefficients on each variable have size
$X^{o(1)}$, $M,N\ll X^{2/3}$ and we order them so that
$N\le M$. In particular $N\ll X^{1/2}$.
\end{itemize}
For the third term in \eqref{eq:vaughan}, group the first
two factors. Their product variable is at most $Z^2$.
Use Type I for values at most $Z$ and otherwise Type II,
since the complementary variable is then at most $2X/Z$.
In the last term take the factors $\mu_{>Z}$ and
$\Lambda_{>Z}*\ind$, both supported above $Z$ and bounded
in modulus by $1$ and $\log(2X)$ respectively. The short
first term of \eqref{eq:vaughan} is Type II with the other
variable fixed at one. Thus this division does not require
$mn$ to be bounded away from zero on the scale $X$.

For Type II estimates separate $f_1(mn/X)$ by first reducing
by bounded variation to $mn\le z$. Point values at jumps can
also be treated by differences of two such cutoffs.

There is an exact separation at logarithmic cost. Choose an
integer $B\asymp N$ strictly greater than all the indices $n$
in the block. For $0\le h<B$ let
\[
 b_h(m)=\frac1B\sum_{1\le j\le\min(B-1,\lfloor z/m\rfloor)}
                                       e(-hj/B).
\]
Then $\ind_{mn\le z}=\sum_{h=0}^{B-1}b_h(m)e(hn/B)$.
The constant coefficient is at most one in modulus. A geometric
sum gives $|b_h(m)|\ll1/\min(h,B-h)$ for $0<h<B$, uniformly
in $m$. Thus $\sum_h\sup_m|b_h(m)|\ll\log(2N)$, and each
separated term has coefficients of the required size after
this factor is allowed for.

Alternatively, replace $z$ by $\lfloor z\rfloor+1/2$.
Truncated Perron inversion
at real part $1/L$ and height $X^{10}$ separates the two variables
at the same cost. The error per pair in the usual
truncation formula is
\[
  \ll (z/(mn))^{1/L}
            \min\big(1,(X^{10}|\log(z/(mn))|)^{-1}\big)
  \ll X^{-9}
\]
for the pairs under consideration. This is negligible in
\eqref{eq:task} even by the trivial estimate $|K_\omega|\ll Yd$.
The resulting imaginary powers cause no loss in \eqref{eq:ls}.
Either separation also applies when we estimate a Type I
sum by a large sieve on both variables.

%% file: pairs.tex
\section{Pairing the short sum with a Vaughan factor}\label{sec:pairs}

For a polynomial $D_M(\omega)=\sum_{m\asymp M}z_m\omega(m)$
with $|z_m|\le X^{o(1)}$, Lemma~\ref{lem:sieve} gives
\[
   \left(\sum_{\omega\in\cF}|D_M(\omega)|^2\right)^{1/2}
                  \ll X^{o(1)}\sqrt M(\sqrt M+V_0).
\]
In this section the symbol $\lesssim$ permits a factor $X^{o(1)}$.
We prove the bound for \eqref{eq:task} under the slightly more
local condition
\begin{equation}\label{eq:local}
                     S\le\sqrt q\,X^{-\lambda}.
\end{equation}
Only this part of the proof needs the upper endpoint of
\eqref{eq:band}. In particular it works for a single dyadic
block of $s$ even when $P$ is larger.

\subsect{Below the cube root}
Suppose $X^{\lambda/8}\le S\le X^{1/3-\lambda/8}$.
For Type I use P\'olya--Vinogradov both for $K_\omega$ and
for the second variable at each fixed $m$. Inserting these
bounds directly into \eqref{eq:task} gives
\begin{equation}\label{eq:smallI}
       \lesssim \frac{V_0^2 M S e}{Sde}
                \le S^2 M\ll X^{1-\lambda/4}.
\end{equation}
For Type II use P\'olya--Vinogradov on $K_\omega$ and Cauchy
on the two other factors. By \eqref{eq:ls} the contribution is
\begin{align}
  &\lesssim \frac{\sqrt{S e X}}{Sde}
                        (\sqrt M+V_0)(\sqrt N+V_0)\notag\\
  &\ll \frac X{\sqrt S}+X^{5/6}\sqrt S+X^{1/2}S^{3/2}.
                                        \label{eq:smallII}
\end{align}
These three terms are respectively at most $X^{1-\lambda/16}$,
$X^{1-\lambda/16}$ and $X^{1-3\lambda/16}$. At $S=X^{1/3}$ the last two
terms reach $X$. To go further we keep the mean square scale
of $K_\omega$ when multiplying by the shorter Vaughan factor.

\Needspace{5\baselineskip}
\begin{lem}\label{lem:pair}
For $H$ as in \eqref{eq:K} and $D_N$ as above,
\begin{equation}\label{eq:pair}
 \left(\sum_{\omega\in\cF}|D_N(\omega)K_\omega|^2\right)^{1/2}
       \lesssim \sqrt{NH}\big(\sqrt N(Se)^{1/4}+V_0\big).
\end{equation}
\end{lem}

\begin{proof}
We can use whichever of $K_\omega$ and its complex conjugate
puts the product inside the absolute value in the form of a
Dirichlet convolution. If $H\le\sqrt{S a}$, take the conjugate
in \eqref{eq:K}, splitting positive and negative indices.
The sign contributes at most a factor of modulus one to each
sum. There are $O(H)$ indices when the sum is nonempty.
The coefficients of the product have squared norm
$\lesssim NH$ by Cauchy over the divisors of each product.
Its length is $O(NH)$, so \eqref{eq:ls} proves \eqref{eq:pair}.

If $H>\sqrt{Sa}$, Poisson summation with the primitive
character gives
\begin{equation}\label{eq:dualK}
      K_\omega=\frac{H\tau_{\rm G}(\overline\omega)}{s a}
                  \sum_{j\ne0}\omega(j)\wh W(jH/(s a)).
\end{equation}
Here $\wh W(v)=\int W(x)e(-vx)\dd x$ and
$\tau_{\rm G}(\omega)=\sum_{b\bmod sa}\omega(b)e(b/(sa))$
has absolute value $\sqrt{sa}$. The dual length is
$J_0=Sa/H<\sqrt{Sa}$. The dependence on $s$ inside $\wh W$
must be separated before using the large sieve.

On $J\le |j|<2J$ put $U_j(v)=\wh W(j/(vJ_0))$. Write
\[
    U_j(s/S)=U_j(1)+\int_1^2\ind_{v\le s/S}U'_j(v)\dd v.
\]
Both $U_j$ and $U'_j$ are $O_B((1+J/J_0)^{-B})$ on $[1,2]$
for every fixed $B$. The point is that for fixed $v$ the
indicator merely restricts the family in \eqref{eq:ls}.
We can therefore integrate after taking the square mean norm.
Equivalently one can use Fourier inversion in
$\log((|j|/J)/(s/S))$ for each sign, with a fixed smooth cutoff.
Two derivatives give the same bound on the integral of
the absolute value of the transform.

Terms with $|j|>X^{10}$ can first
be dropped to arbitrary power accuracy. By the same divisor
bound and \eqref{eq:ls} the contribution of the block to the
left side of \eqref{eq:pair} is
\[
   \lesssim \frac H{\sqrt{Sa}}(1+J/J_0)^{-B}
                    \sqrt{N J}\big(\sqrt{N J}+V_0\big).
\]
Sum over dyadic $J\ge1$ with $B>2$. The result is bounded
by the expression with $J$ replaced by $J_0$, even for
$J_0<1$. Since $H\sqrt{J_0}/\sqrt{Sa}=\sqrt H$,
this proves the lemma.
\end{proof}

\subsect{Up to the square root of the modulus}
Let $X^{1/3-\lambda/8}<S\le\sqrt q\,X^{-\lambda}$.
For Type II apply Cauchy, then \eqref{eq:ls} to the longer
factor and \eqref{eq:pair} to the product of the other two.
The bound for \eqref{eq:task} is
\begin{equation}\label{eq:largeII}
  \lesssim \frac{\sqrt{XH}}{Sde}
      (\sqrt M+V_0)\big(\sqrt N(Se)^{1/4}+V_0\big).
\end{equation}
The two relevant ratios satisfy
\[
      \frac{\sqrt M}{V_0}\ll X^{\lambda/8},\qquad
      \frac{\sqrt N(Se)^{1/4}}{V_0}
                \ll X^{1/4}S^{-3/4}\le X^{3\lambda/32}.
\]
As $H\le Yd$, \eqref{eq:largeII} is
$\lesssim\sqrt{XY}\, S X^{\lambda/4}\le X^{1-3\lambda/4}$.
This last step explains the endpoint. If we used only
$|K_\omega|\lesssim\sqrt{Se}$ at this point, the term
$X^{1/2}S^{3/2}$ in \eqref{eq:smallII} would still be present.

For Type I let $M_1$ denote the original first length,
$M_1\ll X^{1/3}$. If $M_1\ge Y X^\lambda$, separate the two
variables and order their lengths $M\ge N$. Then
$M\ll q X^{-\lambda}$ and $N\ll X^{1/2}$.
Use \eqref{eq:largeII} with just the second ratio estimate.
This gives
\[
       \lesssim \sqrt{XY}
          \big(\sqrt q\,X^{-\lambda/2}+S\big) X^{3\lambda/32}
        \ll X^{1-2\lambda/5}.
\]
If $M_1<Y X^\lambda$, apply P\'olya--Vinogradov to the
second variable with the product cutoff in place. Apply
Cauchy and \eqref{eq:ls} to \eqref{eq:K} directly. The result is
\begin{align*}
 &\lesssim \frac{M_1\sqrt{Se}}{Sde}
                       V_0\sqrt H(\sqrt H+V_0)\\
 &\ll M_1\sqrt{S Y}(\sqrt Y+S)
       \ll X^\lambda(SY)^{3/2}\le X^{1-\lambda/2}.
\end{align*}
Indeed the present range forces $q>X^{2/3+7\lambda/4}$,
so $S\ge\sqrt Y$, and $SY\le\sqrt{XY}\,X^{-\lambda}$ with
$Y\le X^{1/3}$. The smallest savings, before the
$X^{o(1)}$ losses, occur in \eqref{eq:smallII} and at the
end of Section~\ref{sec:split}. Thus any fixed
$0<\kappa<\lambda/16$ works in \eqref{eq:mixed}, with the
threshold allowed to depend on $\kappa$. This proves
Proposition~\ref{pr:mixed}.

%% file: size.tex
\section{The norm of the test on primitive characters}\label{sec:size}

We prove Proposition~\ref{pr:size} in the wider band
\eqref{eq:sizeband}. Orthogonality on all characters would
naturally cost $\vp(q)$ in place of $\prim(q)$. To keep the
precise normalisation, we first transform the polynomial on
primitive characters and only then carry out conductor inversion.

\subsect{Fractions in lowest terms}
For the moment allow the general coefficients in \eqref{eq:defB}.
Expanding Ramanujan sums into divisors gives
\[
      B(m)=\Phi(m/X)\sum_{d\mid m} b'_d,\qquad
          b'_d=d\sum_{d\mid\ell}\mu(\ell/d)b_\ell .
\]
In this section $d$ indexes the divisor sum in the test.
Apply Poisson summation in $m/d$ for
$\chi\in\cF_{q,\sigma}$. Writing
$G_\sigma(v)=\wh\Phi(v)+\sigma\wh\Phi(-v)$ for $v>0$, we obtain
\begin{equation}\label{eq:BPoisson}
 \frac{B_\chi}{\sqrt X\,\tau_{\rm G}(\chi)/\sqrt q}
   =\sum_{d,j\ge1}\frac{\sqrt Y}{d}\,b'_d\,G_\sigma(jY/d)
                             \chi(d)\overline{\chi(j)}.
\end{equation}
The zero frequency vanishes and the two signs of the frequency
have been combined. By Plancherel,
\begin{equation}\label{eq:planch}
            \int_0^\infty |G_\sigma(v)|^2\dd v=\norm{\Phi}_2^2 .
\end{equation}
Indeed $|G_\sigma|^2$ extends evenly, and $G_\sigma$ is
the transform of $\Phi(x)+\sigma\Phi(-x)$. The two summands
have disjoint supports.

Group the pairs $(d,j)$ by the reduced fraction they define.
Using $d,j$ now for coprime integers, the sum on the right
of \eqref{eq:BPoisson} runs over $(dj,q)=1$, with $b'_d$
replaced by
\begin{equation}\label{eq:reduce}
    B_d^\circ=\sum_{(h,q)=1}\frac{b'_{dh}}h
       = d\sum_{a\mid\rad(q)}\mu(a)b_{da}\qquad ((d,q)=1).
\end{equation}
Here $\rad(q)=\prod_{p\mid q}p$. Indeed the coefficient of
$d b_{da}$ on the left is
$\sum_{h\mid a,(h,q)=1}\mu(a/h)$. At a prime outside $q$
this vanishes for every positive exponent, while at primes of
$q$ it leaves the M\"obius function. The restriction
$(h,q)=1$ in \eqref{eq:reduce} will produce the local factors
needed in the norm.

\subsect{A spacing observation}
The following elementary statement also applies to powers of
the polynomial. A positive rational $x=d/j$ with $(dj,q)=1$
defines a unit modulo each divisor of $q$, and we put
$\chi(x)=\chi(d)\overline{\chi(j)}$.

\Needspace{7\baselineskip}
\begin{lem}\label{lem:fractions}
Let $x$ range over distinct positive reduced fractions with
numerators at most $U$ and denominators at most $J$, all units
as above. For $Z_1=UJ\le q$ and any coefficients $c_x$,
\begin{equation}\label{eq:frac}
    \EE\abs{\sum_x c_x\chi(x)}^2
       =\left(1+O(Z_1 q^{-1+o(1)})\right)\sum_x|c_x|^2
\end{equation}
for $q\not\equiv2\bmod4$ sufficiently large.
\end{lem}

\begin{proof}
Apply \eqref{eq:orth} to these fractions. If $r>2Z_1$,
the congruence $x\equiv y\bmod r$ forces $x=y$ by clearing
denominators. The congruence $x\equiv-y\bmod r$ is impossible.
For smaller $r$ the number of fractions in any one residue class
is $O(\log(2J)+Z_1/r)$. Indeed, among denominators between $D$
and $2D$ the fractions are in $(0,U/D]$ and distinct members of
one class are separated by at least $r/(4D^2)$. Sum the bound
$1+4UD/r$ over dyadic $D\le J$. By Cauchy, the sum of squares
of the coefficients grouped by residue classes is at most this
multiplicity times $\sum_x|c_x|^2$. The same bound applies to
the inner product of that vector with its reflection.
Consequently replacing both sums by their large-$r$ evaluations
costs $O(Z_1 q^{o(1)})\sum_x|c_x|^2$ before normalisation,
since there are $q^{o(1)}$ divisors $r\mid q$. The resulting
coefficient is $\prim(q)/2$, and \eqref{eq:parity} gives
\eqref{eq:frac}.
\end{proof}

Truncate the reduced sum at $j\le J=(P/Y)X^\lambda$. Its tail
is $O_A(X^{-A})$ for each $A$ by rapid decay, even in absolute
values. Now $PJ\le q X^{-\lambda}$ by \eqref{eq:sizeband}.
Lemma~\ref{lem:fractions} gives
\begin{equation}\label{eq:Dq}
    X^{-1}\EE |B_\chi|^2
       = D_q+O(X^{-\lambda+o(1)}),\qquad
 D_q=\sum_{(d,q)=1}\frac{|B_d^\circ|^2}d
             \frac Yd\sum_{\substack{j\ge1\\(j,dq)=1}}
                                      |G_\sigma(jY/d)|^2 .
\end{equation}
To see that $D_q\le X^{o(1)}$, use \eqref{eq:reduce} and
$\sum_{j\ge1}|G_\sigma(jY/d)|^2\ll_\Phi d/Y$,
which holds also when $d<Y$ by rapid decay.

\subsect{Keeping the leading coefficient}
For the sharp band in \eqref{eq:sharp}, \eqref{eq:reduce} reads
\begin{equation}\label{eq:localBd}
        B_d^\circ=\frac{\mu(d)d}{\vp(d)}S_d,\qquad
        S_d=\sum_{\substack{a\mid\rad(q)\\ da\in I}}
                                  \frac1{\vp(a)} .
\end{equation}
To estimate all $d$ at once, keep the condition $da\in I$
until the sampling error has been summed. Inclusion and
exclusion and the bounded variation of $|G_\sigma|^2$ give
\[
   \frac Yd\sum_{\substack{j\ge1\\(j,dq)=1}}|G_\sigma(jY/d)|^2
      =\frac{\vp(dq)}{dq}\norm{\Phi}_2^2
                + O_\Phi(\tau_0(dq)Y/d).
\]
Indeed, for each divisor of $dq$ compare the sum over its
multiples with the integral in \eqref{eq:planch}. The estimate
holds for every step size. Each term in $S_d$ has
$Y/d\le a X^{-\lambda}$, so
\[
       \frac Yd S_d
         \le X^{-\lambda}\sum_{a\mid\rad(q)}\frac a{\vp(a)}
         \le X^{-\lambda+o(1)} .
\]
Combine this with $S_d\le q/\vp(q)$ in \eqref{eq:localBd}.
The total sampling error in $D_q$ is at most
\[
    X^{o(1)}\sum_{d\le P}\frac{S_d^2Y}{d^2}
       \le X^{-\lambda+o(1)}.
\]

The coefficient of $\norm\Phi_2^2$ in the main term is
\[
    M_I=\frac{\vp(q)}q\sum_{(d,q)=1}\frac{\mu^2(d)}{\vp(d)}S_d^2
       \le \sum_{(d,q)=1}\frac{\mu^2(d)}{\vp(d)}S_d
       = H_I .
\]
The inequality follows from
$0\le S_d\le\prod_{p\mid q}(1+1/(p-1))=q/\vp(q)$.
For the equality, every squarefree $\ell\in I$ has a unique
decomposition into a divisor of $\rad(q)$ and a number coprime
to $q$. With \eqref{eq:Dq} this proves
Proposition~\ref{pr:size}.
The bound $M_I\le H_I$ is uniform even when $q$ has many
small prime divisors.

%% file: finish.tex
\section{Returning to the residue classes}\label{sec:finish}

Take $q\ge X^{2/3+\delta}$, $q\le X$ and
$0<\lambda<\delta/10$. For $q\not\equiv2\bmod4$, use
\[
       I=[(X/q)X^\lambda,\sqrt q\,X^{-\lambda}].
\]
Proposition~\ref{pr:mixed}, \eqref{eq:parity} and
\eqref{eq:signal} give
\begin{equation}\label{eq:mixedmain}
        \EE A_\chi\overline{B_\chi}
           = X H_I\int f\overline\Phi+o(XL).
\end{equation}
All errors here are uniform for the stated $q$ and the fixed
data. To see the cost of smoothing directly, expand
$\EE|A_\chi-B_\chi|^2\ge0$. With Proposition~\ref{pr:size}
and \eqref{eq:mixedmain} this gives
\[
  \EE|A_\chi|^2\ge
    XH_I\big(\norm f_2^2-\norm{f-\Phi}_2^2\big)-o(XL).
\]
Thus a squared approximation error is all that we lose.
Optimising over scalar multiples of a nonzero $\Phi$ gives
the equivalent projection bound
\begin{equation}\label{eq:projection}
        \EE |A_\chi|^2
         \ge X H_I\frac{|\int f\overline\Phi|^2}{\norm\Phi_2^2}
                   -o(XL).
\end{equation}
The band has width
$H_I=\log(q^{3/2}/X)-2\lambda L+O(1)\gg_\delta L$.
For a prescribed error, first take $\lambda$ small and choose
$\Phi\in C_c^\infty(0,2)$ close enough to $f$ in $L^2(0,2)$.
Now let $X$ tend to infinity. In the first bound no division
is needed, even for $f$ of norm zero. This proves
Theorem~\ref{th:conductor}.

To account for imprimitive characters, choose a fixed
$0<\gamma<\delta/2$. The proportion of characters modulo $q$
with conductor $r<q X^{-\gamma}$ is
\[
      \le \frac1{\vp(q)}
          \sum_{\substack{r\mid q\\ r<q X^{-\gamma}}}\prim(r)
                    \le X^{-\gamma+o(1)} .
\]
Each of the remaining characters is induced by a unique primitive
character modulo $r\ge X^{2/3+\delta/2}$. Conversely each such
primitive character induces a single character modulo $q$
when $r\mid q$. By \eqref{eq:powers} the change in $A_\chi$
under induction is $O_f(L^2)$, so the change in the normalised
$L^2$ norm over this set is $O_f(L^2)$ by the triangle inequality.
The lower bound for the primitive norm follows by applying
Theorem~\ref{th:conductor} at each $r$ with
$\log(r^{3/2}/X)\ge\log(q^{3/2}/X)-3\gamma L/2$. This gives
the required bound after taking $\gamma$ arbitrarily small
and using \eqref{eq:parseval} with $f=\ind_{[0,1]}$.
In particular the argument covers $q\equiv2\bmod4$, proving
Theorem~\ref{th:variance}.

\subsect{A consequence for zeros of one character at a time}
For a smooth test the lower bound also has a spectral
interpretation. Liu \cite[(1.6), (4.2) and Theorems 1 and 3]{Liu}
relates a form factor for zeros of a single Dirichlet
$L$-function, averaged over primitive characters of prime
conductor, to a smooth version of Hooley's variance.
Here we give the implication of Theorem~\ref{th:conductor}
for this statistic, with each parity considered separately
and also for composite conductors.

Let $F\in C_c^\infty(0,\infty)$ and put
$\widetilde F(s)=\int_0^\infty F(t)t^{s-1}\dd t$.
For $X=q^u$ and fixed $0<\delta<1/2$, uniformly in
$1\le u\le3/2-\delta$ and $q\not\equiv 2\bmod4$, we have
\begin{equation}\label{eq:zeros}
 \EE \abs{\sum_{\rho_\chi}\widetilde F(\rho_\chi)
                       X^{\rho_\chi-1/2}}^2
       \ge\left((3/2-u)\norm F_2^2-o_{\delta,F}(1)\right)\log q .
\end{equation}
The sum runs over the nontrivial zeros with multiplicity.
It converges absolutely by rapid decay in the strip and the
zero count per unit interval in Section~\ref{sec:density}.
Writing $\gamma_\chi=-i(\rho_\chi-1/2)$ and
$g(t)=\widetilde F(1/2+it)$ gives Liu's zero weight
$g(\gamma_\chi)q^{iu\gamma_\chi}$. The multiset of
$\gamma_\chi$ is invariant under complex conjugation by
the functional equation and conjugation of the character.
Thus the second factor in the squared modulus is the sum with
$g^\#(z)=\overline{g(\overline z)}$ and the opposite frequency,
even without GRH.

To prove \eqref{eq:zeros}, start with Mellin inversion for
$A_\chi(F)$ and move the integral of
$-(L'/L)(s,\chi)\widetilde F(s)X^s$ from $\Re s=2$ to
$\Re s=-1/2$. The new integral is $O_F(X^{-1/2}\log(2q))$
by the functional equation and rapid decay.
One can take horizontal segments at heights avoiding zeros
as in Section~\ref{sec:density}. The possible trivial zero
at zero costs $O_F(1)$. Therefore the sum inside
\eqref{eq:zeros} equals $-X^{-1/2}A_\chi(F)+O_F(X^{-1/2})$.

There is a shorter way to obtain the precision needed here.
For the compact support form of the explicit formula
\cite{Zeta23}, take
\[
 k(v)=e^{v/2}F(e^v),\qquad k_X(v)=k(v-\log X).
\]
The transform used in that formula is
\[
    \int_{\R} k_X(v)e^{ivz}\dd v
      =X^{iz}\widetilde F(1/2+iz).
\]
In particular $z=\gamma_\chi$ gives the weight in \eqref{eq:zeros}.
For large $X$ the support of $k_X$ lies in $(0,\infty)$.
The conductor term vanishes since it is proportional to
$k_X(0)$. Of the two prime terms only the one at $\log n$
remains, giving $-X^{-1/2}A_\chi(F)$. On the real line the
translation changes just the phase of the transform. Thus the
gamma integral is $O_F(1)$, by the logarithmic growth of
the gamma logarithmic derivative on the two fixed lines
corresponding to the parities. This bounded error is already
$o(\sqrt{\log q})$ uniformly in $\chi$.

In either argument apply Theorem~\ref{th:conductor} and the
triangle inequality for the probability $L^2$ norm. If the
support extends beyond two, apply that theorem at
$C X$ to $f(t)=F(Ct)$ for a sufficiently large fixed $C\ge1$.
Then $C\norm f_2^2=\norm F_2^2$ and the loss of $\log C$
in the width is bounded. The range of $u$ leaves a fixed
power margin for this rescaling. This proves \eqref{eq:zeros}.
Averaging these same-character pairs gives no estimate for
products formed from two independently varying characters
with a residue class weight.

%% file: exceptional.tex
\section{A second large sieve, now over the modulus}\label{sec:exceptions}

Keep the hypotheses of Theorem~\ref{th:except}. In this
section set $Y_0=X/Q$ and take $P_0=Y_0 X^\theta$ with
fixed $0<\theta<\delta$. Use a single choice of coefficients in
\eqref{eq:defB} throughout $\cQ$. In Proposition~\ref{pr:mixed} the
coefficients could depend on $q$. Here the input to the
adjoint large sieve must be fixed before we vary $q$.
The saving $\kappa$ may be small if we ask for a
small loss in the exponent of the exceptional count.

\Needspace{7\baselineskip}
\begin{prop}\label{pr:mean}
For any $\nu>0$ there is $\kappa>0$ such that
\eqref{eq:mixed} holds outside $O(P X^\nu)$ moduli in $\cQ$.
If $P\le X^v$ with $1/3\le v\le2/5$, the count may be
replaced by $O_v(X^{F(v)+\nu})$, with $F$ as in
Theorem~\ref{th:except}. Implied constants may depend on the
weights and on $\delta,\theta,\nu$.
\end{prop}

We prove the first count here. Section~\ref{sec:density}
proves the second and both
\hyperref[sec:joint]{refinements} of Section~\ref{sec:question}. In the application we take the
coefficients \eqref{eq:sharp}. Then \eqref{eq:signal} holds
for every $q\in\cQ$, and Proposition~\ref{pr:size} applies
uniformly when $q\not\equiv2\bmod4$, since
$P_0\ge (X/q)X^\theta$ and $\theta<\delta$.

\subsect{Making the character coefficients independent of $q$}
Return to \eqref{eq:orth} and the decomposition of
Section~\ref{sec:split}. The loss in \eqref{eq:remove} is
at most $Y_0 P X^{o(1)}\le X^{1-2\delta+o(1)}$.
To separate the weights, write
\[
  \overline{\Phi(\epsilon n/X+kr/X)}
   =\overline{\Phi(\epsilon x_1+x_2 x_3)},\qquad
    (x_1,x_2,x_3)=(n/X,k/(Y_0d),q/Q).
\]
Use smooth cutoffs on a fixed box and Fourier inversion in
three variables. There is now a bounded weight depending
on $r$ but independent of the characters. The weights on $n$
and $k$ are independent of $r$. In \eqref{eq:K} the length is
$H=Y_0 d/g$.

Choose $0<\lambda<\min(\theta/10,\nu/10)$.
All blocks $S\le\sqrt Q X^{-\lambda}$ have a power saving for
each $q$. Indeed the small conductors of Section~\ref{sec:split}
require only $uST\gg Y_0 X^\lambda$, and the bounds of
Section~\ref{sec:pairs} hold with $Y$ replaced by $Y_0$ and
$q$ by $Q$ in the length constraints. This leaves
\begin{equation}\label{eq:longS}
                    \sqrt Q X^{-\lambda}<S\le P .
\end{equation}
In particular the remaining characters are nonprincipal.

Fix $d,e,u,a,t$ and the auxiliary frequencies. In
\eqref{eq:divk}, fix $b\mid t$ and group $r$ by the value
of $(b,r)$. For each of these values, the progression in $k$
is fixed. The conditions on $r$ can be placed in a bounded
outer weight along with $\vp(r)/r$ and the restriction
$(e,r)=1$. Indeed the condition $(s,r)=1$ is already expressed
by $\overline{\omega(r)}$. In passing from $\psi$ to its
inducing character, the factor at $r$ remains unchanged
because $(e,r)=1$.

After extracting $1/t$, the sum to estimate therefore takes
the form
\begin{equation}\label{eq:rdual}
     w_r\sum_{\omega\in\cF} z_\omega\overline{\omega(r)},
  \qquad |w_r|\ll1,\qquad
  |z_\omega|\le \frac{X^{o(1)}\sqrt{S e}}{Sde}
                               |A_\omega(f_1)|.
\end{equation}
Here the bound on $z_\omega$ follows from \eqref{eq:coeff}
and P\'olya--Vinogradov in \eqref{eq:K}.
The coefficient is independent of $r$. It can include arbitrary
phases such as $\chi(\epsilon)$ and the character evaluated at
the step of the progression. The map from the pair
$(\chi,\psi)$ to $\omega$ for these fixed data is injective.

\subsect{Summing the squares}
Apply the dual inequality of Lemma~\ref{lem:sieve} over
$Q/d\le r\le 2Q/d$ and its direct form to the sums in
$A_\omega(f_1)$. The second moment of \eqref{eq:rdual} is at most
\begin{align}
  &\ll X^{o(1)}
       (Q/d+S^2 e)\frac{S e}{S^2d^2e^2}(X+S^2 e)X\notag\\
  &\ll X^{2+o(1)}
       \left(\frac{Q}{S d^3 e}+\frac S{d^2}\right)
                 \left(1+\frac{S^2e}{X}\right).
                                                \label{eq:dual2}
\end{align}
The remaining sums over $b\mid t$, over possible values of
$(b,r)$ and over the coprimality steps cost $X^{o(1)}$ by the
triangle inequality in the square mean. For $t$ itself use the
same inequality and $\sum_{t\asymp T}1/t\ll1$. The Fourier
integrals cause only bounded losses as in
Section~\ref{sec:split}.

For each $q$ the number of choices of $d,e,u,a$ is
$X^{o(1)}$. Thus Cauchy at each $q$ permits us to sum the
second moment bounds directly over $d\le 2Q$ and its divisors.
Using $e\le d$ and the harmonic sum over $d$ in
\eqref{eq:dual2} yields a bound
\[
      \ll X^{2+o(1)}(Q/S+S)(1+S^2/X)
              \ll X^{2+2\lambda+o(1)}P
\]
by \eqref{eq:longS}. There are only logarithmically many
dyadic blocks in each variable. The number of moduli with
error larger than $X^{1-\kappa}$ is therefore at most
$P X^{2\lambda+2\kappa+o(1)}$. Take, for instance,
$\kappa=\lambda/32$, so the smaller blocks are covered by
the individual estimates and $2\lambda+2\kappa<\nu$.
This gives the first count of Proposition~\ref{pr:mean}.

\subsect{Transferring the counts to the variance}
For \eqref{eq:eA} choose the sharp band $[P_0,P]$ in
\eqref{eq:sharp}. The argument giving \eqref{eq:projection}
works for $q\not\equiv2\bmod4$ outside the relevant
exceptional set.
Its width is
\[
                H_I=\log(PQ/X)-\theta L+O(1).
\]
Taking $\theta$ sufficiently small and approximating $f$
as in Section~\ref{sec:finish} gives any fixed loss $\eps L$
in \eqref{eq:eA}, independently of the permissible loss
$\nu$ in the exceptional set exponent. For either sign
the choice of the smooth approximant precedes the choice
of the exceptional set. We take the union over both signs
and over the weights needed for the two assertions.

For \eqref{eq:eV} we detail the cost of induction. Omit
conductors below $q X^{-\gamma}$ as in
Section~\ref{sec:finish}, with $\gamma>0$ small. Write the
others as $r=q/b$, $b\le X^\gamma$. For each $b$, use
\eqref{eq:eA} for $f=\ind_{[0,1]}$ in the block with lower
endpoint $Q/b$, \emph{the same} $P$ and parameter $\delta/2$
in place of $\delta$. The assumptions hold for $\gamma<\delta/2$.
The loss in $\log(PQ/X)$ is at most $\gamma L$.
The union over $b$ costs a factor at most $X^\gamma$ in the
exceptional count, since $q$ is determined by $b$ and $r$.
If the count depends on $Q$ through $(1+P^2/Q)^4$,
the individual estimate grows by at most $b^4$ when $Q$
is replaced by $Q/b$. The total cost is then
$O(X^{5\gamma})$. For a loss $\nu$ on the count, first
use $\nu/2$ and choose
$\gamma<\min(\eps/4,\nu/20,\delta/2)$. Take the initial
losses in the lower bounds less than $\eps/2$. This gives
the required transfer for all the counts.

%% file: density.tex
\section{Exceptional moduli and moments of prime sums}\label{sec:density}

We first derive the exponent $E(v)$ in \eqref{eq:Ev}.
The rest of the section gives a direct argument using
moments. Readers interested only in the stronger estimate
can start at \hyperref[sec:momentstep]{the passage from a
moment to an exceptional count}. The equation for $\tau$ has a unique solution.
For $g(t)=t+(6(1-t)/(2-t)-1/2)v$ we have
$g'(t)=1-6v/(2-t)^2<0$ on $[2/3,4/5]$, with
$g(2/3)\ge1$ and $g(4/5)\le1$.

The direct large sieve in \eqref{eq:dual2} treats each
$A_\omega(f_1)$ as a polynomial of length $X$. The loss when
$S$ is close to $X^{1/3}$ comes from the term $X$ in $X+S^2 e$.
It is possible to reduce this cost for zeros close to the
critical line. Zeros well to the right will be sufficiently
sparse to treat without the dual large sieve.

\subsect{Input from the explicit formula}
For $1/2\le\beta\le1$ let
\[
                  b(\beta)=\frac{3(1-\beta)}{2-\beta}.
\]
We use the classical density estimate, with
$N(\beta,U,\omega)$ counting the nontrivial zeros in
$\Re s\ge\beta$, $|\Im s|\le U$, with multiplicity,
\begin{equation}\label{eq:density}
      \sum_{m\le M}\sum_{\omega\bmod m}^{*} N(\beta,U,\omega)
          \ll_\zeta (M^2U)^{b(\beta)+\zeta}
          \quad (M,U\ge2,\ \zeta>0).
\end{equation}
This is the Ingham branch of the grand density theorem
\cite[Theorem 10.4]{IK}, with fixed factor one. See also
the proof of \cite[Lemma 3.3]{BST}. The dependence on $\beta$
is important. Replacing $b(\beta)$ throughout by
$12(1-\beta)/5$, as in the conclusion of that lemma, would
lose precision near the critical line.

For a direct check of the exponent, use Corrigan and Zhao
\cite[Theorem 2.2]{CZ} for the family of primitive characters
of conductors at most $M$, at height $U$. Put $D=M^2U$.
The large sieve constant $O(M^2+N)$ at length $N$ gives
$\Delta_U(M,N)\ll D+N$ in their notation, and the integrated
fourth moment of the $L$-functions is at most $D^{1+o(1)}$.
See \cite[(3.2) and Lemma 3.1]{CZ}. Use detection lengths
$D$ and $V_1=D^{3/(4-2\beta)}$, so $D\le V_1\le D^{3/2}$.
For the intermediate length $B\gg D$ in that theorem,
\[
   (D+B) B^{1-2\beta} \exp(-2B/V_1)\ll V_1^{2-2\beta}.
\]
Thus the bound is
$D^{o(1)}(D V_1^{(2-4\beta)/3}+V_1^{2-2\beta})$.
Both terms in parentheses equal $D^{b(\beta)}$.

For each nonprincipal primitive $\omega$ in the range we can
write $A_\omega(f_1)$ as a sum of $O(L)$ terms $A_\beta(\omega)$
indexed by $\beta=1/2+j/L\le1$, $j$ a nonnegative integer,
such that
\begin{equation}\label{eq:slice}
 \begin{split}
      |A_\beta(\omega)|&\le X^{\beta+o(1)},\\
      \sum_{m\le M}\sum_{\omega\bmod m}^{*}|A_\beta(\omega)|
        &\le X^{\beta+o(1)}M^{2b(\beta)}
                          \qquad(2\le M\le 4X^2).
 \end{split}
\end{equation}
Principal characters are omitted in the second line.
Here and in what follows one may replace $o(1)$ in the
exponents by any sufficiently small fixed positive quantity,
choosing $\zeta$ in \eqref{eq:density} accordingly.

We include details because the weight $f$ can have a sharp
endpoint. First use Perron inversion for half-integers $z$
between $3/2$ and $2X+1$, subtracting the value at $3/2$.
The kernel $(z^s-(3/2)^s)/s$ removes the pole at zero of
the Perron factor. For each $\omega$ take a height between
$X^4$ and $X^4+1$ at distance $\gg 1/L$ at both ends from
the zero ordinates. Such a choice follows from the
$O(\log(m(2+|t|)))$ bound on the number of zeros per unit
interval. The standard partial fraction estimate for the
logarithmic derivative gives $O(L^2)$ on the two horizontal
segments from $1+1/L$ to $-1/2$. On $\Re s=-1/2$ the
functional equation gives $O(\log(m(2+|t|)))$.
These classical explicit formula estimates are given in
\cite[Chapter 5]{IK}. Moving the integral to that line
therefore costs $O(L^2)$, including the possible residue at
zero and the Perron truncation error at half-integers.
The contribution of a nontrivial zero $\rho$ is at most
\[
          \ll L\, X^{\Re\rho}/(1+|\Im\rho|).
\]
In particular a zero close to zero does not create an
uncontrolled reciprocal. Group zeros by the intervals
$[\beta,\beta+1/L)$, putting all zeros on the left of the
critical line and the remainder into the first group.
Pass to $f_1$ by summation by parts. The zero count per unit
interval gives the first line of \eqref{eq:slice}. For the
second, sum \eqref{eq:density} over dyadic heights up to
$2X^4$ with the weight $1/U$, using $b(\beta)\le1$.
Take $U=2$ for the zeros of height at most two.
Indeed $U^{b(\beta)-1}\le1$, and the extra
$(M^2U)^\zeta$ is at most $X^{9\zeta}$ for large $X$.
For the first group the trivial count of characters suffices.
All estimates have at most polynomial dependence on the
auxiliary Fourier frequencies of Section~\ref{sec:exceptions}.

\subsect{The sparse part}
Suppose $P\le X^v$ as in Proposition~\ref{pr:mean}, and
$\tau$ is given by \eqref{eq:Ev}. Retain the treatment of the
small $S$ in Section~\ref{sec:exceptions}. For the remaining
blocks \eqref{eq:longS} we have $S\ge X^{1/5}$ on taking
$\lambda$ sufficiently small. Fix a small $\lambda_1>0$.
When $\beta\ge\tau+\lambda_1$, write $b=b(\beta)\le3/4$.
Using \eqref{eq:slice} with $M=2Sa$ in \eqref{eq:rdual},
the absolute sum at one $r$ for the fixed indices is
\begin{equation}\label{eq:sparse}
       \ll X^{\beta+o(1)} S^{2b-1/2}
                      \frac{a^{2b}}{d\sqrt e}
        \le X^{\beta+o(1)} S^{2b-1/2}
\end{equation}
because $a\le e\le d$. If $2b\ge1/2$, the exponent
$\beta+(2b-1/2)v$ is strictly below one with a fixed margin.
Indeed its derivative is $1-6v/(2-\beta)^2<0$ here, and
its value at $\tau$ is one by \eqref{eq:Ev}. If $2b<1/2$, use
$\beta+(2b-1/2)/5$ as an upper bound for the exponent.
This too is bounded away from one on the relevant closed
interval, including the endpoints $b=1/4$ and $\beta=1$.
The sums over $d\mid q$ and the other auxiliary choices cost
only $X^{o(1)}$ at each $q$, as in Section~\ref{sec:split}.
Thus all these terms have an individual power saving.

\subsect{Counting conductors before applying density}
For $\beta\le\tau+\lambda_1$ apply the dual large sieve as
in \eqref{eq:dual2}. Since $Q\le S^2 X^{2\lambda}$, before
the direct large sieve the second moment in $r$ is at most
\begin{equation}\label{eq:countfirst}
       \ll X^{2\lambda+o(1)}\frac S{d^2}
                   \sum_{\omega\in\cF}|A_\beta(\omega)|^2 .
\end{equation}
At this stage using the largest possible value of $a$
throughout would destroy the saving. To apply \eqref{eq:slice} efficiently, group $d\asymp D_0$
and $a\asymp A_0$ before summing the right side.
A given conductor $m=sa$ determines $a\mid m$ up to
$X^{o(1)}$ choices and then fixes $s$. For each such choice,
$d$ is one of $O(D_0/A_0)$ multiples of $a$, since
$a\mid e\mid d$. The choices of $e,u$ cost $X^{o(1)}$.
Each character of conductor $m$ thus occurs with multiplicity
at most $X^{o(1)}D_0/A_0$ in this sum. The steps in $k$
and the sum with weights $1/t$ can be treated by the triangle
inequality as in Section~\ref{sec:exceptions}. Equivalently,
bound each square mean for given $d,e,u,a$ by
\eqref{eq:countfirst} with the sum enlarged to all primitive
characters of conductors $sa$, uniformly in those steps.

Use Cauchy over the divisors of each $q$, then sum
\eqref{eq:countfirst}. Apply both lines of \eqref{eq:slice}
for conductors up to $4SA_0$. With $b=b(\beta)$ the result is
\[
   \ll X^{2\lambda+2\beta+o(1)}\frac S{D_0^2}
                  \frac{D_0}{A_0}(S A_0)^{2b}
   \ll X^{2\lambda+2\beta+o(1)} S^{1+2b}
\]
because $A_0^{2b-1}\ll D_0$ for $b\le1$.
At threshold $X^{1-\kappa}$ the exceptional count is therefore
\[
       \ll X^{2\lambda+2\kappa+o(1)}
       \max_{1/2\le\beta\le\tau+\lambda_1}
                X^{2\beta-2+(1+2b(\beta))v}.
\]
For $\beta\le\tau$ the derivative of the last exponent is
$2-6v/(2-\beta)^2\ge 1/3$. Its value at $\tau$ is
$3v/2+\tau-1$ by \eqref{eq:Ev}. Take $\lambda_1,\lambda$
sufficiently small in terms of $\nu$, then $\kappa$ compatible
with the preceding individual savings and with $\nu$, and
finally the power losses in \eqref{eq:slice} small enough.
This gives the exponent $E(v)$ for the mixed estimate
and hence for the two lower bounds.

\phantomsection\label{sec:momentstep}
\subsect{From a moment to an exceptional count}
We now work directly with the prime sums. In \eqref{eq:rdual}
we can use two different estimates for the same coefficients.
Large prime sums are scarce and we add their contributions
in absolute value for each $r$. For the smaller ones we use
the adjoint large sieve. A moment strictly between the first
and second controls both parts.

Keep the small blocks of Section~\ref{sec:exceptions}.
We may also remove the blocks $S<X^{1/3-\lambda/8}$ by
the individual estimates. In fact \eqref{eq:smallI} and
\eqref{eq:smallII} use no upper bound on $S$ in terms of
$q$, and Section~\ref{sec:split} treats the smallest
conductors. Thus, putting $V=\max(S,(2X)^{1/3})$, we have
\[
  \sqrt Q X^{-\lambda}<S\le P,\qquad
  S\le V\ll S X^{\lambda/8}.
\]

For a piece $A_\omega$ of the prime sum write $C_\omega$
for either of the following products,
\[
    \sqrt S\, A_\omega,\qquad
    J_\omega A_\omega,\qquad J_\omega=K_\omega/\sqrt d .
\]
In each case the coefficients in \eqref{eq:rdual} satisfy
\[
           |z_\omega|\ll X^{o(1)}
                     \frac{|C_\omega|}{S e\sqrt d}.
\]
The first bound uses $e\le d$ after P\'olya--Vinogradov.
The second follows from \eqref{eq:coeff} before
P\'olya--Vinogradov. The second choice will save a
power of $X$ when the sum over translates is short.

Suppose that, for some fixed $1<p<2$,
\begin{equation}\label{eq:pmoment}
         \sum_{\omega\in\cF}|C_\omega|^p
                           \ll X^{o(1)} e\,M .
\end{equation}
All pieces are chosen independently of $r$.
We suppress polynomial dependence on auxiliary frequencies,
which we integrate against rapidly decreasing functions.
For $\rho>0$ split at
\[
        B_0=\left(\frac{M X^{-1+\rho}}{S\sqrt d}\right)^{1/(p-1)} .
\]
Above $B_0$ the sum of the $|C_\omega|$ is at most
$X^{o(1)}e M B_0^{1-p}$. This gives
$\ll X^{1-\rho+o(1)}$ for every $q$ after the prefactor.
Below $B_0$ the sum of squares is at most
$X^{o(1)} e M B_0^{2-p}$. Including the prefactor, the
dual large sieve multiplies this bound by at most
\[
       X^{o(1)}\frac{Q/d+S^2 e}{S^2 d e^2}
          \ll X^{2\lambda+o(1)}\frac 1{de} .
\]
Dividing by $X^{2-2\kappa}$ and substituting $B_0$ gives
\begin{equation}\label{eq:jointcost}
       d^{-p/(2p-2)}
       \left(\frac{M}{X^p}\right)^{1/(p-1)}
              S^{-(2-p)/(p-1)}
\end{equation}
times $X^{2\lambda+2\kappa+\rho(2-p)/(p-1)+o(1)}$.

We add the large parts in the supremum norm and the small
parts in the square mean before counting exceptions at
threshold $X^{1-\kappa}$. As in Section~\ref{sec:exceptions}
there are only $X^{o(1)}$ choices of divisors at a fixed
$q$, so we may sum \eqref{eq:jointcost} over $d\le2Q$
and its divisors. We will retain a summable power of $d$.
The triangle inequality also treats the integrals and
the polynomially weighted frequencies. Thus $p$ may vary
over a fixed finite set across pieces.

For our first choice $C_\omega=\sqrt S A_\omega$, put
$M=S^{p/2}M_p$. Thus we seek an upper bound
$X^{o(1)}eM_p$ on the $p$-th moment of $A_\omega$.
After summing over $d$, the cost in
\eqref{eq:jointcost} becomes
\begin{equation}\label{eq:pcount}
  \left(\frac{M_p}{X^p}\right)^{1/(p-1)}
     S^{(3p-4)/(2p-2)}.
\end{equation}
For $8/7\le p\le8/5$ one can replace $S$ by $V$
here at a cost $O(X^{\lambda/4})$, since the exponent
of $S$ is at least $-2$.

\subsect{The factors of a prime sum}
The two polynomial estimates we need are proved at the
start of Section~\ref{sec:hybrid}. We recall that
$\mathbb M_U$ sums over $\omega$ in the family and integrates
in height with measure $\dd t/U$ on $[-U,U]$. In particular
$\mathbb M_U 1\ll S^2 a$. We use
\eqref{eq:hybrid} and \eqref{eq:smooth4} with
$D=S^2a\le V^2 e$. In our application $Sa\le Pq\le X^2$.

By partial summation it suffices to treat the prime sums
up to an arbitrary $z\le 2X$. The cost depends on the
supremum and variation of the weight, so has at most
polynomial growth in our Fourier frequencies. Use
Heath-Brown's identity \cite[Lemma~1]{HBid} of depth five
with M\"obius variables cut off at $(2X)^{1/5}$, as
in the proof of Lemma~\ref{lem:hybrid}. Split the M\"obius
variables into dyadic intervals and put smooth dyadic
partitions on the other variables. We take lower endpoints
of supports as lengths, raising them to 1 if necessary
since the variables are positive integers. Discard boxes
for which the product $Y_2$ of the lengths exceeds $2X$.
In particular $Y_2\le V^3$. Fixed multiplicative constants
in upper bounds for supports are harmless.

Each box gives a piece in \eqref{eq:pmoment}.
Move $z$ to a half-integer and use Perron inversion on
$\Re s=1/L$ truncated at $X^{10}$, as in
Section~\ref{sec:vaughan}. The error per tuple before
weighting is $O(X^{-9})$ since the product is $O(X)$
and its distance to the cutoff is at least $1/2$.
The total error is negligible even after summing trivially
over the family. For $U/2<|t|\le U$, $U\ge2$, the kernel
is $O(1/U)$ and for $|t|\le1$ it is $O(L)$. These
bounds are independent of $z$ since $|z^s|\ll1$.
We may therefore take absolute values under the integral
before taking the maximum over $z$ for each character.
Absorb the real powers in the coefficients. Write $B$
for the product of the polynomials from the box, with twist
$\omega(n)n^{-it}$. By H\"older in $t$ and the triangle
inequality over the height ranges it suffices to bound
$\mathbb M_U |B|^p$ or $\mathbb M_U|B J_\omega|^p$
as appropriate, for $1\le U\le2X^{10}$.
We choose $p$ using only the lengths.

If $B_1,\ldots,B_j$ are subproducts in which each original
factor occurs a total of $k$ times, repetitions allowed, then
\begin{equation}\label{eq:cover}
   \mathbb M_U |B|^{2k/j}
     \le \prod_{i=1}^j(\mathbb M_U |B_i|^2)^{1/j}.
\end{equation}
This is H\"older applied to $|B|^k=\prod_i|B_i|$.
For a product of length $N$ the bound from
\eqref{eq:hybrid} is $X^{o(1)} e N\max(V^2,N)$, by the
divisor bound on its coefficients. In particular, if
all the lengths are at most $V^2$ then we may take
$M_p=V^2 X^{p/2}$ at $p=2k/j$.

\subsect{Choosing the moment according to the number of groups}
Suppose first that a single length $M$ exceeds $V$.
That factor is smooth, possibly with a logarithm. Its
fourth moment is at most $X^{o(1)} e V^2 M^2$ by
\eqref{eq:smooth4}. The remaining product has length
$N=Y_2/M\le V^2$. Apply \eqref{eq:cover} to the square
of the smooth factor and two copies of the remaining
product. This gives
\[
           p=4/3,\qquad M_p=V^2 X^{2/3}.
\]
It contributes $V^6/X^2$ to \eqref{eq:pcount}, with
$V$ substituted for $S$.

Otherwise merge any two factors whose lengths have
product at most $V$ until this is no longer possible.
At most five groups remain, since three disjoint pairs
would have product above $V^3$. If a group has complement
of length at most $V^2$, take the square of this group
and two copies of the complement. This gives the same
estimate as before and covers all cases with at most
three groups.

If there are $r=4$ or $5$ groups left and each complement
has length above $V^2$, take all $r$ complements.
Each group occurs $r-1$ times. The bound for length $N$
is now $X^{o(1)} e N^2$. Thus $p=2(r-1)/r$ and
$M_p=X^p$, giving $V^{1/2}$ and $V^{2/3}$ respectively
in \eqref{eq:pcount}. For five groups there is a second
choice. Each triple omits a pair of product above $V$,
so has length at most $V^2$. Taking all ten triples uses
each group six times. Thus $p=6/5$ and $M_p=V^2X^{3/5}$,
giving $V^9/X^3$. Overall the count before losses is
bounded by
\begin{equation}\label{eq:firstgain}
      \max\left(\frac{V^6}{X^2},V^{1/2},
                    \min\left(\frac{V^9}{X^3},V^{2/3}\right)\right).
\end{equation}

\subsect{Keeping the sum over translates}
Near $V=X^{1/3}$ the term $V^{1/2}$ in
\eqref{eq:firstgain} prevents a count below $X^{1/6}$.
We return to the original factors and keep $J_\omega$.
Put
\[
  h=\max\left(\frac52,\frac{\log(2X)}{\log V}\right),
      \qquad Y_1=\max(Y_0,2X/V^2),\qquad \frac52\le h\le3.
\]
We will prove the maximal estimate
\begin{equation}\label{eq:eight}
 \sum_{\omega\in\cF}
   \left(|J_\omega|\max_{0\le z\le 2X}
          \abs{\sum_{n\le z}\Lambda(n)\omega(n)}\right)^{8/7}
       \ll X^{o(1)}a^{8/7} V^2(XY_1)^{4/7}.
\end{equation}
The parameters here are those of \eqref{eq:K} with $Y=Y_0$,
in particular $H=Y_0d/g$ and $a\mid e\mid d$.
The proof also gives the estimate without the sum over
translates. With $J_\omega=Y_1=1$ the right side is
$X^{o(1)}a(S^2+X^{2/3})X^{4/7}$, for any family as at
the start of Section~\ref{sec:hybrid}.

Here is the effect of \eqref{eq:eight} on the count.
With $p=8/7$, use $M=a^{1/7}V^2(XY_1)^{4/7}$ in
\eqref{eq:pmoment}, by partial summation and $a\le e$.
The cost in \eqref{eq:jointcost} is
\[
         \frac{a}{d^4}\left(\frac VS\right)^6
                     \left(\frac{V^2Y_1}{X}\right)^4.
\]
We have $a/d^4\le d^{-3}$, $V/S\ll X^{\lambda/8}$ and
$V^2Y_1/X=\max(V^2/Q,2)\ll X^{\lambda/4}(1+P^2/Q)$.
For both choices of $C_\omega$ take, for instance,
$0<\lambda<\min(\theta/10,\nu/20)$, $\rho=\lambda$
and $\kappa=\lambda/32$. The small blocks and large
values then save more than $\kappa$.
The total power loss, including the factor following
\eqref{eq:jointcost}, is at most
$2\lambda+2\kappa+6\rho+6\lambda/8+\lambda+o(1)<\nu$.
This gives the fourth power in the
\hyperref[sec:joint]{first refinement}.

\subsect{Lengths allowed with the sum over translates}
For a product $D_N$ of length $N$ we shall use
\begin{align}
  \mathbb M_U |J_\omega D_N|^2
       &\ll X^{o(1)} a V^2 Y_1 N
                       \quad (N\le V^{h-1}),\label{eq:carried}\\
  \mathbb M_U |J_\omega|^8
       &\ll X^{o(1)} a^2 V^2 Y_1^4.\label{eq:trans8}
\end{align}
Without $J_\omega$, length $V^2$ was allowed in the
second moment. Attaching $J_\omega$ reduces it to
$V^{h-1}=\max(V^{3/2},2X/V)$. We work at each fixed
height in $D_N$. The sum $K_\omega$ carries no twist
in that height.

For \eqref{eq:carried}, the proof of Lemma~\ref{lem:pair}
with $a$ in place of $e$ gives
\[
 \sum_{\omega\in\cF}|K_\omega D_N|^2
       \ll X^{o(1)} NH (S^2a+N\sqrt{Sa}).
\]
This suffices for $N\le V^{3/2}$ since $H/d\le Y_0$.
For $N\le 2X/V$ use the dual expansion
\eqref{eq:dualK} for every $H$. It gives instead
\[
 \sum_{\omega\in\cF}|K_\omega D_N|^2
       \ll X^{o(1)} NH (S^2a+N Sa/H).
\]
Indeed, if the original sum is nonempty then $H\gg1$,
so the dual length $J_0=Sa/H$ is polynomially bounded.
On $|j|\asymp J$, separate the dependence on $s/S$
as in that lemma. Up to the factor $H/\sqrt{Sa}$ and
rapid decay in $J/J_0$, the cost in the square mean
is at most $X^{o(1)}(S^2a+NJ)NJ$. Sum the norms dyadically
to get the bound at $J=J_0$, even for $J_0<1$.
Now $NS\le2X\le V^2 Y_1$. This proves \eqref{eq:carried}.

\par\Needspace{6\baselineskip}
For \eqref{eq:trans8}, if $H\le\sqrt{Sa}$, apply the
large sieve to the fourth power of $K_\omega$, splitting
signs before taking the norm. This gives
$\sum |K_\omega|^8\ll X^{o(1)}H^4(S^2a+H^4)$.
If $H>\sqrt{Sa}$, take the eighth norm on each segment
of the dual expansion, again using the large sieve for
the fourth power. Before the outside factor and the
decay, the bound to the eighth power is
$X^{o(1)}(S^2a+J^4)J^4$. Summing the norms and restoring
the factor gives
\[
 \sum |K_\omega|^8\ll X^{o(1)}
       (H/\sqrt{Sa})^8(S^2a+J_0^4)J_0^4
       \ll X^{o(1)}\big(H^4 S^2 a+(Sa)^4\big).
\]
In each case the result is at most $X^{o(1)}H^4 S^2 a^2$.
Divide by $d^4$ to get \eqref{eq:trans8}.
When $J_\omega=Y_1=1$, \eqref{eq:carried} follows from
\eqref{eq:hybrid}, and \eqref{eq:trans8} holds with $a$
in place of $a^2$ by counting characters.

\subsect{Four short products and three others}
To prove \eqref{eq:eight}, it now suffices to show
for each box that
\[
       \mathbb M_U |B J_\omega|^{8/7}
              \ll X^{o(1)}a^{8/7} V^2(XY_1)^{4/7}.
\]
Write $x_i=\log M_i/\log V$ for the original lengths.
They are nonnegative and sum to at most $h$. Suppose
first that each $x_i\le2/3$. Four copies of the list
can be split into four lists of sum at most $h-1$
and three of sum at most 2. At $h=3$, for instance,
seven equal entries $3/7$ allow only four entries
per list. Seven lists of four use every entry four times.

Here is a construction for unequal entries. Order the
$m$ entries above $1/3$ so that $x_1\ge\cdots\ge x_m$.
We have $m\le8$. In what follows $145$, for example,
means the three entries with these indices.
\begin{itemize}
\item For $m\le5$, pad with zeros to five.
If $x_2+x_3\ge1$, use $145,245,345,45$ for the four
short lists and three copies of $123$ for the others.
The largest short list omits $2,3$.
If $x_2+x_3<1$, use $15,234,345,345$ and $123,124,125$.
Now $x_4\le x_3<1/2$, so every short list has sum at
most $3/2\le h-1$.
\item For $m=6$, take four copies of $123$, whose
complement has sum above 1. In each remaining list put
$456$ with one entry repeated in turn. We have
$2x_4+x_5+x_6\le2$ by order if $x_4\le1/2$, and otherwise
by subtracting $2x_4$ from $4x_4+x_5+x_6\le3$.
\item For $m=7$ or 8, write the ordered list four times
in succession. For seven entries cut this into seven
lists of four. For eight entries cut it into four lists
of five followed by three of four. Each list has distinct
indices and omits at least three, so has sum below $h-1$.
\end{itemize}
Insert each copy of each smaller entry wherever it fits.
If $x\le1/3$ fits nowhere, the sum already inserted plus
this entry exceeds $4(h-1)+6-6x\ge4h$, an impossibility.

Attach $J_\omega$ to each of the four short products.
By \eqref{eq:cover} the seven second moments give
the power $8/7$ of $|B J_\omega|$. Use \eqref{eq:carried}
four times and \eqref{eq:hybrid} three times.
The product of the seven lengths is at most $(2X)^4$,
which gives the required bound even with $a$ in
place of $a^{8/7}$.

\subsect{When one of the original factors is long}
To treat the remaining boxes we use the following mixed
version of the smooth estimate. Let $F_M$ be a smooth
factor of length $M$ and $D_N$ a product of length $N$.
Then
\begin{equation}\label{eq:dualproduct}
     \mathbb M_U|F_M D_N|^2
               \ll X^{o(1)} a V^2 MN\qquad (N\le V M).
\end{equation}
For this, use the functional equation as in the proof
of \eqref{eq:smooth4}, with $M$ in place of the smooth
length there. The dual expansion with
$J=X^\zeta SaU/M$ holds for every $M$, for any fixed
$\zeta>0$. If $J<1$ the dual sum is empty with the
same tail bound. On returning to the critical line the
outside factor has modulus $\sqrt M$ times the integrable
Mellin weight. At each Mellin ordinate, conjugate the
dual polynomial inside the absolute value. Its twist
is now $\omega(j)j^{-it}$, the same as in $D_N$.
On a dyadic segment $j\asymp J'$ its coefficients are
$O((J')^{-1/2})$, so those of the product with $D_N$
have squared norm at most $X^{o(1)}N$ by the divisor bound.
Apply \eqref{eq:hybrid} to this product. The cost is
\[
      S^2a+NJ/U\ll X^\zeta a V^2
\]
since $N\le V M$ and $S\le V$. Minkowski's inequality
for the segments and the Mellin integral proves
\eqref{eq:dualproduct} by taking $\zeta$ arbitrarily small.

Let $m=\max x_i>2/3$ and $M=V^m$. The corresponding factor
is smooth since the M\"obius entries are at most $3/5$.
When $m\ge1$ the complementary product has length at most
$V^2$. The fourth moment argument above gives
$\mathbb M_U|B|^{4/3}\ll X^{o(1)}a V^2 X^{2/3}$.
Combine this with \eqref{eq:trans8} by H\"older using
$7/8=3/4+1/8$. The power of $a$ in the result is
$(8/7)(3/4+2/8)=8/7$, as required.

For $2/3<m<1$ leave this factor alone and merge any two
remaining entries of sum at most 1 until every remaining
pair has sum above 1. There are at most four such groups.
Indeed five would have sum greater than $5/2$ by adding
their ten pair inequalities, while $h-m<7/3$.
Append empty groups to make four.

If one of these groups has size $b\ge h-1-2m$, take its
square and two copies of its complement. The square has
length at most $V^2$ since $b\le1$. In the complement
the factors accompanying $F_M$ have total size at most
$h-m-b\le1+m$, so \eqref{eq:dualproduct} applies.
Thus the same four-thirds moment bound holds and we
again apply \eqref{eq:trans8}.

Otherwise each of the groups has size below
$h-1-2m<2/3$. With $F_M$ as a fifth factor take the
ten triples. The four triples omitting $F_M$ have size
at most $3(h-1-2m)\le h-1$, since $h-1\le3m$.
The others place next to $F_M$ two groups of total size
at most $4/3<1+m$, so \eqref{eq:dualproduct} applies to them.

To include the sum over translates, take two copies of
each triple. Attach $J_\omega$ to each of the eight
products omitting $F_M$ and add $J_\omega^4$ as a
twenty-first product. Each of the original factors
and $J_\omega$ now occurs twelve times.
The geometric mean of the second moment estimates gives
the power $24/21=8/7$ in \eqref{eq:cover}. The extra
factor of $a$ in \eqref{eq:trans8} enters to the power
$1/21\le1/7$. This proves \eqref{eq:eight}. With
$J_\omega=Y_1=1$ the same argument has no extra factor
of $a$ in any of the cases.

\subsect{Comparison of the three exponents}
For $P\le X^v$ with $1/3\le v\le2/5$, the fourth power
bound costs $O(X^{12v-4})$ before losses, since
$P^2/Q\le P^3/X$. Taking the smaller of this and
\eqref{eq:firstgain} gives $O(X^{G(v)})$ since $V\ll X^v$.
The maximum in the definition of $G(v)$ consists, in
increasing order of $v$, of the four pieces
\[
        v/2,\qquad 9v-3,\qquad 2v/3,\qquad 6v-2
\]
with transitions at $6/17,9/25,3/8$. The first piece
is replaced by $12v-4$ up to $v=8/23$. Comparing these
linear functions at the endpoints and at the break
$7/20$ of $F$ shows that $G(v)\le F(v)$, with equality
only at $9/25$ and $2/5$.

To compare $F$ with $E$, let $t_0=1+F(v)-3v/2$.
It lies in $[2/3,4/5]$, where $g$ decreases. We have
\[
 (2-t_0)(g(t_0)-1)=
 \begin{cases}
 (3v-1)(3/4-v), & v\le7/20,\\
 20(2/5-v)(v-33/100),& v\ge7/20 .
 \end{cases}
\]
Thus $t_0\le\tau$ by \eqref{eq:Ev}, with equality only at
$v=1/3,2/5$. This proves $F(v)\le E(v)$ with the same
equality cases. In particular $G$ is strictly smaller
than $E$ for $1/3\le v<2/5$. The argument following
\eqref{eq:eight} and the transfer at the end of
Section~\ref{sec:exceptions} now prove
Proposition~\ref{pr:mean}, Theorem~\ref{th:except}
and both refinements of Section~\ref{sec:question}.

\subsect{What a uniform bound for twisted prime sums adds}
For comparison we give the argument behind
\texttt{smallerSet} in the
\hyperref[sec:formal]{formal development}. The input
beyond the direct proof is
\[
     \max_{z\le 2X}\abs{\sum_{n\le z}\Lambda(n)\omega(n)}
                     \ll X^{1/2+o(1)}
\]
for primitive nonprincipal characters of conductor at most
$2X^2$. This follows by the explicit formula above if
the associated $L$-functions do not vanish in $\Re s>1/2$.
The conductors here are those of the expansion of a
translate and may differ from $q$.

Retain the sum $K_\omega$ of \eqref{eq:K} in
\eqref{eq:rdual}, in place of its individual
P\'olya--Vinogradov bound. For smooth $W$, with uniform
bounds up to first derivatives, we have
\[
   \sum_{\omega\in\cF}|K_\omega|^2\ll S^2aH,
   \qquad H\le Y_0d .
\]
Indeed, at a fixed modulus $m=sa$, remove complete periods
from a prefix on each side of zero. For a remaining segment
of length $h<m$ the sum of squares over the nonprincipal
characters is at most $mh$ by orthogonality. Here $h\ll H$
and partial summation preserves the estimate. Summing
over $s$ gives the claim.

The bound on $z_\omega$ before applying
P\'olya--Vinogradov is
$X^{o(1)}|A_\omega(f_1)K_\omega|/(Sde)$.
By partial summation, the prime estimate and the dual
sieve, the square sum over $r$ costs at most
\[
 X^{1+o(1)}\frac{Q/d+S^2 e}{S^2d^2e^2}\, S^2aY_0d
 \ll X^{2+o(1)}\left(\frac1{d^2}+\frac{S^2}{Qd}\right).
\]
The remaining sums are as in Section~\ref{sec:exceptions}.
This gives $O_\nu(X^\nu(1+P^2/Q))$ exceptions for every
$\nu>0$. When passing to the variance, applying the bound
at $Q/b$ and taking the union over $b\le X^\gamma$ costs
at most $X^{2\gamma}$, which can be absorbed in $\nu$.

For prescribed $\eta\ge0$, $c>0$ with $s=\eta+c<1/6$,
take $Q=X^{2/3-\eta}$, $P=X^{1/3+s+\beta}$ and a loss
$\beta L$ in \eqref{eq:eV}. Here $\beta>0$ is sufficiently
small and we take $\delta<\min(c,1/6-s-\beta)$.
The lower bound is $cXL$. We have $P^2/Q=X^{3\eta+2c+2\beta}$.
Thus the direct estimate from \eqref{eq:eight} gives
$O_{\eta,c,\nu}(X^{12\eta+8c+\nu})$ exceptions and
the extra prime sum bound gives
$O_{\eta,c,\nu}(X^{3\eta+2c+\nu})$, taking
$8\beta<\nu/2$ and using a count loss of $\nu/2$.
Both estimates apply throughout
$[Q,X]$ by summing the dyadic bounds.

%% file: hybrid.tex
\section{A hybrid first moment for an interval}\label{sec:hybrid}

We now turn to Theorem~\ref{th:short}. There are two changes
in passing to $(X,X+Z]$. The translates have length about
$Z/q$ in the shift index, but the factors in a convolution
identity for $\Lambda$ still have product of order $X$.
We keep both scales by integrating a Dirichlet polynomial
over heights up to $X/Z$. Later we shall also have to handle
a phase depending on the starting point in the norm of the
test.

Let $\cF$ be any family of nonprincipal primitive characters of
conductors $sa$, $S\le s<2S$, with $a$ fixed and $Sa\le X^2$.
We take $S\ge1$. If $1/2<S<1$, only $s=1$ is possible and
one can take $S=1$ at the cost of a constant.
Put $D=S^2a$. In this section $\mathbb M_U$ denotes the
sum over $\omega\in\cF$ followed by $U^{-1}\int_{-U}^U\dd t$.
The normalisation leaves the character sum unaveraged.

\Needspace{7\baselineskip}
\begin{lem}\label{lem:hybrid}
For $1\le Z\le X$, $T=X/Z$ and $f$ as in
Theorem~\ref{th:short},
\begin{equation}\label{eq:firstH}
   \sum_{\omega\in\cF}|D_\omega|
      \ll_f X^{o(1)}
       \left(D\sqrt X+\sqrt D\, X^{4/5} T^{-1/2}+X/T\right).
\end{equation}
The dependence on $f$ is through its supremum and total variation.
\end{lem}

\subsect{Two polynomial estimates}
For coefficients supported at $m\asymp M$,
\begin{equation}\label{eq:hybrid}
 \mathbb M_U\abs{\sum_m z_m \omega(m)m^{-it}}^2
                 \ll (D+M/U)\sum_m|z_m|^2
                 \qquad(U\ge1).
\end{equation}
Indeed, by Plancherel, for each $\omega$ the integral before
normalisation is at most a constant times
\[
 U^2\int_{\R}\abs{\sum_{v<\log m\le v+1/U}
                      z_m\omega(m)}^2\dd v,
\]
since the Fourier transform, in angular frequency, of the
window has modulus $\gg1/U$ for $|t|\le U$. Use
Lemma~\ref{lem:sieve} with spacing parameter $S^2a$ in
intervals of length $O(1+M/U)$ and integrate over $v$.
Each $m$ occurs on a set of measure $1/U$, proving
\eqref{eq:hybrid}.

A smooth factor admits a fourth moment without a length
restriction. For $F\in C_c^\infty(0,\infty)$ and $1\le N,U\le X^{12}$,
\begin{equation}\label{eq:smooth4}
  \mathbb M_U\abs{\sum_{n\ge1}F(n/N)\omega(n)n^{-it}}^4
                         \ll_F X^{o(1)}D N^2.
\end{equation}
Fixed powers of $L$ in the derivative bounds of $F$ can be
absorbed in $X^{o(1)}$ for a fixed compact support.
For $N\le\sqrt{Sa U}$ apply \eqref{eq:hybrid} to the square.
The coefficients have squared norm at most $X^{o(1)}N^2$
by the divisor bound and $N^2/U\le Sa\le D$.

For $N>\sqrt{Sa U}$ use the functional equation of a primitive
Dirichlet $L$-function. With $\widetilde F(w)=\int_0^\infty
F(v)v^w\dd v/v$, the polynomial is the integral of
$\widetilde F(w)N^w L(w+it,\omega)$ against
$\dd w/(2\pi i)$ on $\Re w=2$. Move to $\Re w=-1$,
using nonprincipality, and replace $L(w+it,\omega)$ by
\[
       C_\omega(w+it)\sum_{j\ge1}
                    \overline{\omega(j)}j^{w+it-1}.
\]
For $\omega(-1)=(-1)^b$ and some $|\epsilon_\omega|=1$,
\[
 C_\omega(z)=\epsilon_\omega
    \left(\frac{sa}{\pi}\right)^{1/2-z}
    \frac{\Gamma((1-z+b)/2)}{\Gamma((z+b)/2)}.
\]
It has modulus one on the
critical line, no pole on its left, and for $A\ge1$ satisfies
\[
   |C_\omega(-A+i u+it)|
       \ll_A (Sa U(1+|u|))^{1/2+A}\qquad(|t|\le U)
\]
by Stirling's formula. These are the standard functional
equations in \cite[Chapter 5]{IK}.

Fix $\zeta>0$. Truncate the dual sum at
$J=X^\zeta Sa U/N$, with error $O_B(X^{-B})$ for each $B$.
For the tail alone move to $\Re w=-A$. Its contribution is
$\ll_{A,F}(Sa U)^{1/2}(Sa U/(NJ))^A$, using rapid
decay of $\widetilde F$. For example, take $A>(B+10)/\zeta$.
Move the finite sum to $\Re w=1/2$.
With $u=\Im w$ fixed, the character polynomial there has
coefficients $j^{-1/2+i u}$ twisted by $j^{it}$. The factor
involving $C_\omega$ lies outside the polynomial and may
be dropped in the norm. By \eqref{eq:hybrid} for the conjugate
family, applied to the square on dyadic blocks, the fourth
moment of the dual polynomial is
$\ll X^{o(1)}(D+J^2/U)$, since the squared coefficient norm
of the square on each block is $X^{o(1)}$.
Now $J^2/U\le X^{2\zeta} Sa$. Use Minkowski to integrate
against $\widetilde F$, restore $|N^w|^4=N^2$ and take
$\zeta$ arbitrarily small. This proves \eqref{eq:smooth4}.

\begin{proof}[Proof of Lemma~\ref{lem:hybrid}]
On the sampled points, partial summation reduces the problem
to a bound uniform over subintervals of $(X,X+Z]$. This
step retains the actual endpoint values of $f$. We can move
the ends of a subinterval to half-integers without changing
the sum.

We use Heath-Brown's identity \cite{HBid}. Depth five
suffices here, since we shall need a smooth weight only on
variables longer than about $X^{1/5}$. Put $h=5$ and
$M_0=\mu_{\le(2X)^{1/h}}$. Then
\[
    \Lambda(n)=\sum_{j=1}^h(-1)^{j-1}\binom hj
       (M_0^{*j}*\ind^{*(j-1)}*\log)(n)\qquad(n\le 2X).
\]
Here convolution power zero denotes the unit mass at one.
Indeed $(\ind_{\{1\}}-M_0*\ind)^{*h}$ vanishes up to $2X$,
since each factor is supported strictly above $(2X)^{1/h}$.
Expand and convolve with $\Lambda$ to obtain the displayed
identity. The argument works unchanged with $h=10$.

Insert smooth dyadic partitions on all variables.
The factors without M\"obius coefficients have smooth weights,
possibly including a logarithm. Retain the boxes meeting the
product constraint, so the product of their scale lengths is
comparable to $X$. Use scale one at the lower end of each
dyadic partition, choosing a smooth cutoff supported away
from zero since only positive integers occur. For example, take
a smooth $\Psi$ equal to one up to $2/3$ and zero from $8/9$
onwards. The weights $W(t)=\Psi(t/2)-\Psi(t)$ satisfy
$\sum_{i\ge0}W(n/2^i)=1$ for every positive integer $n$.
Separate the constraint by the difference
of two Perron integrals on $\Re w=1/L$ truncated at $X^{10}$.
As in Section~\ref{sec:vaughan} the truncation error is negligible,
since there are $X^{1+o(1)}$ tuples per box and
$|\cF|\ll X^4$. The difference of kernels is
$\ll\min(T^{-1},(1+|t|)^{-1})$. To see the first bound,
integrate $z^{w-1}$ between the two half-integers at distance
at most $Z+1$. The real powers can be absorbed into the weights.

We claim that the mean $\mathbb M_U$ of the absolute product
of polynomials from each box is
\begin{equation}\label{eq:box}
       \ll X^{o(1)}\left(D\sqrt X+\sqrt D\,X^{4/5}U^{-1/2}
                                      +X/U\right).
\end{equation}
Describe lengths by their logarithms divided by the logarithm
of their product. These exponents are nonnegative with sum one.
For a sufficiently large fixed $C$ and $\rho=C/L$, each
M\"obius variable has exponent at most $1/5+\rho$.
The margin $\rho$ absorbs the fixed constants from the
supports of the weights.

If a subproduct has exponent in $[2/5-\rho,3/5+\rho]$, its length $M$
and the complementary length $N$ are both $\ll X^{3/5}$.
Each group has coefficients bounded by $X^{o(1)}$ using
divisor bounds. Cauchy and \eqref{eq:hybrid} give
\[
     \ll X^{1/2+o(1)}(\sqrt D+\sqrt{M/U})
                              (\sqrt D+\sqrt{N/U}),
\]
which suffices. If a single factor has exponent above $3/5+\rho$,
it is smooth. By Cauchy and \eqref{eq:smooth4} its second
moment is at most $X^{o(1)}D$ times its length.
Use \eqref{eq:hybrid} for the complement of length
$O(X^{2/5})$ and Cauchy once again, giving \eqref{eq:box}.

In the remaining case every exponent is below $2/5-\rho$.
Call one large if it exceeds $1/5+\rho$. Two large ones must
sum to more than $3/5+\rho$, so there are at most three.
Starting at zero or at one large exponent, add the small
ones successively. No step from below $2/5-\rho$ can jump
over the excluded interval. Thus the resulting sum stays
below $2/5-\rho$. With at most two large exponents the total
would be less than $4/5$, a contradiction. Hence exactly
three are large.
Adding their three pairwise inequalities shows that their
sum exceeds $9/10$. Each comes from a smooth factor by the
choice of $\rho$.
The remaining product has length $M\ll X^{1/10}$, possibly
equal to one. Apply H\"older with four equal exponents,
\eqref{eq:smooth4} to the three smooth polynomials and
\eqref{eq:hybrid} to the square of the remaining polynomial.
The bound is
\[
     \ll X^{1/2+o(1)}D^{3/4}(D+M^2/U)^{1/4}
        \ll X^{1/2+o(1)}(D+X^{1/5}/U).
\]
This completes \eqref{eq:box}. On each dyadic height range,
including $|t|\le1$, multiply \eqref{eq:box} by
$O(\min(1,U/T))$. Each term is then bounded by its value at
$U=T$ up to a constant. For the middle term this uses
$\min(1,U/T)/\sqrt U\le1/\sqrt T$. Summing over the height
ranges and the boxes proves \eqref{eq:firstH}.
\end{proof}

%% file: intervals.tex
\section{The cost of moving the starting point}\label{sec:intervals}

We prove Theorem~\ref{th:short}. Let $Y_1=Z/q$ and choose
$0<\lambda<\delta/10$. For $\Phi\in C_c^\infty(0,1)$ take
\[
  I=[Y_1 X^\lambda,(Z/R)X^{-\lambda}],\qquad
  B(m)=\Phi((m-X)/Z)\sum_{\ell\in I}\frac{\mu(\ell)}{\vp(\ell)}
                                                     c_\ell(m).
\]
Write $P=(Z/R)X^{-\lambda}$ for the upper endpoint.
The admissible widths in this band come directly from the
three terms in Lemma~\ref{lem:hybrid}.

\subsect{The mixed estimate}
We claim that for $q\not\equiv2\bmod4$,
\begin{equation}\label{eq:shortmixed}
  \EE D_\chi\overline{B_\chi}
      =\sum_{X<n\le X+Z}\Lambda(n) f((n-X)/Z)
                 \overline{B(n)}+O(Z X^{-\kappa})
\end{equation}
for some $\kappa>0$. As in Section~\ref{sec:split}, write
$q=dr$ and $m=\epsilon n+kr$. The interval for $k$ now has
length $O(Y_1 d)$ around $(1-\epsilon)X/r$. Only $k=0$
with $\epsilon=1$ produces the diagonal. In the normalisation
by $q$ of \eqref{eq:mixed}, replacing the parity count there
costs $O(Y_1 X^{o(1)})$. The cost in
\eqref{eq:remove} is $Y_1P X^{o(1)}$, which saves a power
relative to $Z$ since $P\le q X^{-\lambda}$. Fourier
separation uses the identity
\[
 \frac{m-X}{Z}=\epsilon\,\frac{n-X}{Z}
                     +\frac{kr-(1-\epsilon)X}{Z}.
\]
Thus all variations are bounded independently of the shift,
up to the same integrable frequency factors as before.

For the negative sign the interval for $k$ may be far from
zero. To handle this, sum over $t$ first. Uniformly for
$0<|kr|\ll X$,
\[
   \sum_{t\asymp T_0}\frac{|c_t(kr)|}{t\vp(t)}
      \ll \frac{X^{o(1)}}{T_0^2}\sum_{t\asymp T_0}(t,kr)
      \ll X^{o(1)}/T_0.
\]
Use the divisor bound for $|kr|$ in the last step. As there
are $O(Y_1 d)$ choices of $k$, this replaces \eqref{eq:countk}
after summation over $t$. In particular the principal term
is $O(ZX^{-\lambda+o(1)})$ as in Section~\ref{sec:split}.

For small conductors we can save more by keeping the character
sum together. For a modulus $m_0\le 2Z$ and any integer $w$,
primitive orthogonality gives
\[
 \sum_{X<n\le X+Z}
  \abs{\sum_{\omega\bmod m_0}^{*}
                 \omega(\epsilon n)\overline{\omega(w)}}
 \le \sum_{b\mid m_0} b(Z/b+1)\ll Z\tau_0(m_0).
\]
Indeed the sum vanishes if $w$ is a nonunit and otherwise
one counts $n$ in a single residue class modulo each $b$.

Set $P_0=Y_1 X^\lambda$. When $Se<X^{2\lambda/3}$,
use the last inequality with $m_0=sa$ and $w=-kr$ in
\eqref{eq:unit}--\eqref{eq:ram}, before taking absolute values
in the family. For fixed $s,a$ the pairs of characters there
give the full primitive family modulo $sa$ on units, by the
Chinese remainder theorem. The extra coprimality conditions
only restrict $n$ or $k$. The factor $\Lambda(n)$ costs
$O(L)$. Thus \eqref{eq:coeff}, the sum over $t$ and
$uST_0\gg P_0$ give the bound
\[
     \ll ZX^{o(1)}\frac{Y_1}{\vp(e)T_0}
       \ll ZX^{o(1)}\frac{S Y_1}{P_0}
       \le ZX^{-\lambda/3+o(1)},
\]
since $u\mid e$. For $s=a=1$ the same estimate includes
the principal term already treated.

For $Se\ge X^{2\lambda/3}$ retain the nonprincipal characters.
P\'olya--Vinogradov still applies to the translated interval.
Use it on the translate sum and apply Lemma~\ref{lem:hybrid}
with $D=S^2a$. With the prefactor in \eqref{eq:task} we obtain
\[
  \ll X^{o(1)}\left(S^{3/2}\sqrt X
       + S^{1/2} X^{4/5}\sqrt{Z/X}+\frac{Z}{\sqrt{Se}}\right).
\]
Here $a\le e\le d$ and $Sa\le Pq\le X^2$.
The two upper bounds
$S\le(Z^2/X)^{1/3} X^{-\lambda}$ and
$S\le Z X^{-3/5-\lambda}$ save respectively
$X^{3\lambda/2}$ and $X^{\lambda/2}$ relative to $Z$.
The last term saves $X^{\lambda/3}$. This proves
\eqref{eq:shortmixed} after \eqref{eq:parity} is used to
normalise.

\subsect{The cross term from the two signs}
We need the bound
\begin{equation}\label{eq:shortcost}
             \EE|B_\chi|^2\le
                     Z H_I\norm\Phi_2^2+o(ZL).
\end{equation}
The proof of Proposition~\ref{pr:size} applies with scale $Z$,
ratio $Y_1$ and the new transform
\[
       \wh\Phi(v)e(-vX/Z)+\sigma\wh\Phi(-v)e(vX/Z)
           \qquad(v>0).
\]
The pointwise decay is uniform and $P\le\sqrt Z X^{-\lambda}$.
Thus the truncation and the spacing argument leading to
\eqref{eq:Dq} are unchanged. The two separate squares have
uniformly bounded variation and give the desired coefficient.
Differentiating the cross term would cost $X/Z$. We give
a counting argument that avoids this loss.

Write $F(v)=\wh\Phi(v)\overline{\wh\Phi(-v)}$, so
$\wh F$ is supported in $[-2,0]$. Combine the two signs of
$j$, using $F(-v)=\overline{F(v)}$. The extra term in $D_q$
is, up to sign,
\begin{equation}\label{eq:shortcross}
     \sum_{(d,q)=1}\frac{|B_d^\circ|^2}d\,\frac{Y_1}d
       \sum_{\substack{j\in\Z\setminus\{0\}\\ (j,dq)=1}}
                   F(jY_1/d)e(-2jX/(qd)).
\end{equation}
Here $d$ is the reduced numerator of Section~\ref{sec:size}.
The estimate of Section~\ref{sec:size}, now with $Y_1$
in place of $Y$, gives the uniform bound
\[
       \frac{|B_d^\circ|^2}{d}\le
               \frac{X^{-\lambda+o(1)}}{Y_1}.
\]
It follows from $S_dY_1/d\le X^{-\lambda+o(1)}$
and $S_d\le q/\vp(q)$ in \eqref{eq:localBd}.

Since $dq>1$, the coprimality condition already excludes
$j=0$. Include it before expanding that condition. For
$b\mid dq$, the sum over $b\mid j$ with its factor $Y_1/d$
equals, by Poisson summation,
\[
              \frac1b\sum_{n\in\Z}
                      \wh F\left(\frac{nd}{bY_1}+\frac{2X}Z\right).
\]
The term $n=0$ vanishes by support. Split $b=b_1b_2$ with
$b_1\mid d$, $b_2\mid q$, uniquely since $(d,q)=1$.
Writing $d=b_1d'$, a nonzero term requires
\[
      \abs{nd'+2b_2X/q}\le2b_2Y_1,\qquad nd'\ne0.
\]
For each $b_2$ there are $O(b_2Y_1)$ possible integers
$nd'$, all of size $O(X)$, and each has $X^{o(1)}$
representations. Crucially this count is independent of
$b_1$. Thus \eqref{eq:shortcross} is bounded in modulus by
\[
 \ll \frac{X^{-\lambda+o(1)}}{Y_1}
    \sum_{b_2\mid q}\sum_{b_1\le P}
               \frac{b_2Y_1}{b_1b_2}
    \le X^{-\lambda+o(1)}.
\]
This proves \eqref{eq:shortcost} for each parity.

\subsect{Prime mass on the diagonal}
Since $Z\ge X^{3/5+\delta}$ the prime number theorem in short
intervals applies. For precision, use
Guth and Maynard \cite[Corollary 1.3]{GM} on intervals of
length between $x^{17/30+\eps}$ and $x^{0.99}$ starting at $x$.
For any fixed subinterval of positive relative length in
$(X,X+Z]$, subdivide if necessary into equal pieces of lengths
between $X^{0.98}$ and $X^{0.99}$ whenever its length exceeds
$X^{0.99}$. All left endpoints are comparable to $X$.
Logarithmic weights convert the quoted prime counts to the
length of each piece with relative error $o(1)$ uniformly.
The proper prime powers contribute at most $X^{1/2+o(1)}$
in the entire interval. Step function approximation with
respect to this positive measure gives
\[
     \sum_{X<n\le X+Z}\Lambda(n) f((n-X)/Z)\overline{B(n)}
            =Z H_I\int f\overline\Phi+o(ZL).
\]
Indeed every prime in the interval exceeds $P$.
Now use \eqref{eq:shortmixed} and \eqref{eq:shortcost} and
argue as in Section~\ref{sec:finish}, with
$H_I=\log(q/R)-2\lambda L+O(1)$. The same passage to
induced characters applies since reducing $q$ by a factor
at most $X^\gamma$ loses at most $\gamma L$ in $\log(q/R)$.
For $\gamma<\delta/2$, all the retained conductors still
satisfy the hypotheses with $\delta/2$ in place of $\delta$.
This completes Theorem~\ref{th:short}.

%% file: fractional.tex
\Needspace{21\baselineskip}
\section{Fractional moments of the twisted prime sums}\label{sec:frac}

We return to one modulus. Cauchy's inequality used precisely
the second moment of the test. The next question is how much
we lose if we apply H\"older's inequality instead. A bound on
the test by taking absolute values in its divisor expansion
would introduce extra powers of $\log X$. We will keep the
signs and evaluate its even moments.

\Needspace{12\baselineskip}
\begin{thm}\label{th:frac}
Let $k\ge2$ be a fixed integer, $p_k=2k/(2k-1)$ and
$\alpha=\log q/\log X$. Put
\[
           h_k(\alpha)=\frac{(1+1/k)\alpha-1}{2}.
\]
Suppose $q\not\equiv2\bmod4$, $q\le X$ and
$h_k(\alpha)\ge\delta>0$. For either parity,
\begin{equation}\label{eq:fracmain}
 \big(\EE|A_\chi(f)|^{p_k}\big)^{1/p_k}
        \ge\sqrt{XL}\left(
             \frac{\sqrt{h_k(\alpha)}}{(k!)^{1/(2k)}}\norm f_2
                         -o_{k,\delta,f}(1)\right).
\end{equation}
\end{thm}

For $k=2$ this gives \eqref{eq:fourthirds}. As $k$ increases,
the exponent tends to one, while the threshold for $\alpha$
increases to one. In particular we cannot set $p_k=1$ in this
result. Over a block of conductors the situation is different.

\Needspace{8\baselineskip}
\begin{cor}\label{cor:first}
Suppose $\norm f_2>0$ and $X^{2/3+\delta}\le Q\le X/2$.
For either sign $\sigma$ one has
\[
   \frac1{Q^2}\sum_{Q<q\le2Q}\sum_{\chi\in\cF_{q,\sigma}}
                     |A_\chi(f)|\asymp_{\delta,f}\sqrt{XL}.
\]
At least $c Q^2$ of these characters satisfy
$|A_\chi(f)|\ge c\sqrt{XL}$ for some $c=c(\delta,f)>0$.
\end{cor}

\begin{proof}
Each character has the same mass in this average, so the
conductors have weights proportional to $m_{q,\sigma}$.
For real $Q\ge1$ one has
\[
  \abs{\sum_{Q<q\le2Q}m_{q,\sigma}
        -\frac{3Q^2}{4\zeta(2)^2}}
       \le 10Q(1+\log(2Q))^2.
\]
To see how the constant arises, write $S_u(y)=\sum_{n\le y}u(n)$.
Suppose $|S_u(y)-Ay^2|\le Cy$ for $1\le y\le x$ and $|A|\le1$.
Then
\[
  \abs{S_{\mu*u}(x)-\frac{Ax^2}{\zeta(2)}}
  \le x\big(C(1+\log x)+2\big).
\]
Indeed sum $\mu(d)S_u(x/d)$ over $d\le x$. The errors cost
at most $Cx\sum_{d\le x}1/d$, and extending the main term
to infinity costs at most $x^2/\lfloor x\rfloor\le2x$.
Start with $u(n)=n$, $A=1/2$ and $C=1$. The first
inversion gives $\vp$ with error at most $x(3+\log x)$.
The next gives $\prim$ with error at most $5x(1+\log x)^2$.
Subtract at $2Q$ and $Q$, then use \eqref{eq:parity} with
its error of at most one per conductor.

For the probability measure
uniform over these characters, the $L^2$ norm of $A$ is
$\ll_f\sqrt{XL}$ by the multiplicative large sieve, since
$Q^2\ge X$ and $\sum_n|A(n)|^2\ll_f XL$.
The $L^{4/3}$ norm is $\gg_{\delta,f}\sqrt{XL}$ by
\eqref{eq:fourthirds}. Now
$\norm{A}_{4/3}\le\norm{A}_1^{1/2}\norm{A}_2^{1/2}$.
This proves the first assertion. Discard values below a small
multiple of $\sqrt{XL}$ and apply Cauchy to the rest for the
second assertion.
\end{proof}

Here $f$ is fixed as $X$ grows. For a related count in
which the prime weight varies with the scale and the height,
see \cite[\S12, pp.~18--19]{Window}. There the test comes
from a restricted part of the varying weight itself.

\subsect{A smooth band}
Take $w\in C_c^\infty(0,1)$, possibly complex. In
\eqref{eq:defB} use
\begin{equation}\label{eq:smoothb}
  b_\ell=\frac{\mu(\ell)}{\vp(\ell)}
             w\left(\frac{\log(\ell/Y)}{H}\right),
   \qquad Y=X/q,\qquad P=Y\exp H .
\end{equation}
In the rest of the paper $H$ is this logarithmic width.
By an even moment we mean a moment of the absolute value.
Thus $k$ in the next proposition is a positive integer.
The upper bound $H\le L$ follows already from the last
inequality, since $Y\ge1$ and $P^2/Y=Y\exp(2H)$.

\Needspace{11\baselineskip}
\begin{prop}\label{pr:gauss}
Let $k\ge1$ be fixed, $q\le X$, $q\not\equiv2\bmod4$.
For fixed $C,\lambda>0$ suppose
\begin{equation}\label{eq:limitH}
   L^\lambda\le H\le L,\qquad \log Y\le CH,\qquad
                   (P^2/Y)^k\le q X^{-\lambda}.
\end{equation}
Then, uniformly for these parameters,
\begin{equation}\label{eq:moments}
       \EE |B_\chi|^{2k}=(XH)^k
                \left(k!\norm w_2^{2k}\norm\Phi_2^{2k}+o(1)\right).
\end{equation}
\end{prop}

For example, suppose $\log q\sim\log X$ and take
$H=\sqrt{L(1+\log Y)}$. Then $\log Y\le H$, $H\ge\sqrt L$
and $H=o(L)$. For every fixed $k$ we have
$k(\log Y+2H)=o(L)<\log q-L/4$ eventually. Thus
\eqref{eq:limitH} holds with $\lambda=1/4$ and $C=1$.
The threshold for $X$ may depend on $k$.
For nonzero weights and either choice of parity,
$|B_\chi|^2/(XH\norm w_2^2\norm\Phi_2^2)$ converges in law
to an exponential variable of mean one by the method of moments.
Indeed \eqref{eq:moments} gives the limiting moments $k!$,
and the exponential law is determined by its moments since
its moment generating function is finite near zero. This distributional
claim concerns the approximation $B_\chi$ alone.

\begin{proof}[Proof of Theorem~\ref{th:frac} assuming Proposition~\ref{pr:gauss}]
Choose a fixed $0<\delta'<\delta/2$ and let
$H=(h_k(\alpha)-\delta')L$. Then
$(P^2/Y)^k=q X^{-2k\delta'}$.
Moreover $h_k(\alpha)\le 3\alpha/2-1$ for $k\ge2$
in the stated range. Since the support of $w$ is bounded
away from zero, the band \eqref{eq:band} and the assumptions
of Proposition~\ref{pr:gauss} both hold for small fixed
$\lambda>0$ and large enough fixed $C$. By partial summation
in \eqref{eq:sharp}, Proposition~\ref{pr:mixed} gives
\[
     \EE A_\chi\overline{B_\chi}
      =XH\left(\int f\overline\Phi\right)
                    \left(\int\overline w\right)+o(XL).
\]
For fixed nonzero $\Phi,w$, H\"older with exponents $p_k,2k$
and \eqref{eq:moments} now give
\[
  \frac{(\EE|A_\chi|^{p_k})^{1/p_k}}{\sqrt{XL}}
    \ge\frac{\sqrt{h_k(\alpha)-\delta'}}{(k!)^{1/(2k)}}
        \frac{|\int f\overline\Phi|}{\norm\Phi_2}
        \frac{|\int w|}{\norm w_2}-o(1).
\]
Choose $\Phi$ close to $f$ in $L^2(0,2)$ and $w$ close
to one in $L^2(0,1)$. The two ratios can then be made
arbitrarily close to $\norm f_2$ and one, respectively.
The case $\norm f_2=0$ is immediate. Taking $\delta'$
arbitrarily small proves \eqref{eq:fracmain}, since all
these choices can be made before taking $X$ large.
\end{proof}

%% file: euler.tex
\section{The multiplicative diagonal with its signs}\label{sec:euler}

We prove Proposition~\ref{pr:gauss}. The size condition in
\eqref{eq:limitH} makes orthogonality select equality of
products of fractions. For $k>1$ that equality can hold
without matching the individual fractions. The problem is
to evaluate the full diagonal.

\subsect{From characters to rational numbers}
Write $G(v)=\sqrt v\,G_\sigma(v)$ for $v>0$ with $G_\sigma$
as in \eqref{eq:BPoisson}. By \eqref{eq:reduce},
\begin{equation}\label{eq:polyF}
  \frac{B_\chi}{\sqrt X\,\tau_{\rm G}(\chi)/\sqrt q}
   =\sum_{\substack{d,j\ge1\\(d,j)=1\\(dj,q)=1}}
      \frac{\mu(d)d}{\vp(d)\sqrt{dj}}
      \left(\sum_{a\mid\rad(q)}
        \frac{w(\log(da/Y)/H)}{\vp(a)}\right)
          G(jY/d)\,\chi(d)\overline{\chi(j)}.
\end{equation}
Truncate at $j\le J=(P/Y)X^{\lambda/(3k)}$. Rapid decay of
$G$ at infinity makes the error smaller than any negative
power of $X$, even in absolute values. In the $k$th power
of the polynomial on the right, group terms by their rational
product in lowest terms. Its numerator is at most $P^k$
and denominator at most $J^k$, with $(PJ)^k\le q X^{-2\lambda/3}$.
Lemma~\ref{lem:fractions} applies to this polynomial.
To see the grouping rule, $(2/3)(5/7)=(2/7)(5/3)$. It is the
\emph{sum} of all coefficients giving $10/21$ that must
be squared in modulus. Squaring separately would lose the
cross terms before any use of orthogonality.

For each prime $p\nmid q$ take an independent uniform variable
$z_p$ on the unit circle. Extend by complete multiplicativity
and put $z_n=0$ for $(n,q)>1$. Let $\cD$ be the expected
$2k$th absolute moment of the right side of \eqref{eq:polyF}
with $\chi(n)$ replaced by $z_n$. This is precisely the sum
of squared moduli after grouping by the rational products.
Undoing the truncation in this expectation is again permissible
by absolute bounds.
Equivalently, for the truncated polynomial one may take
independent uniform roots of unity of order $m$ at the
finitely many primes involved. It suffices to take
$m>k(1+\log J/\log 2)$. In each rational product a prime
has exponent between $-k\log J/\log 2$ and $k$, since
the numerators are squarefree. Equality of exponents modulo
$m$ therefore detects exact equality. Thus
\begin{equation}\label{eq:exactdiag}
  X^{-k}\EE |B_\chi|^{2k}=
       (1+O(X^{-2\lambda/3+o(1)}))\cD + O_A(X^{-A}).
\end{equation}

\subsect{Separating the two weights}
Use indices $h\in I_+=\{1,\ldots,k\}$ for the polynomial
and $h\in I_-=\{k+1,\ldots,2k\}$ for its complex conjugate.
Write $\epsilon_h=1,-1$ respectively and let $w_h,G_h$
be the original or the conjugate functions accordingly.
Conjugate the functions before inverting them. In each factor
use the variables
\[
  s_h=(2+i y_h)/H,\qquad t_h=1/H+i u_h
\]
with measures $\dd y_h/(2\pi)$ and $\dd u_h/(2\pi)$.
The two transforms are
\[
  W_h(y)=\int_\R w_h(v)e^{(2+i y)v}\dd v,
   \qquad \widetilde G_h(t)=
              \int_0^\infty G_h(v)v^t\frac{\dd v}{v}.
\]
They decay rapidly in the respective imaginary variables,
uniformly for the lines used here. For $G_h$ this follows
by integration by parts in $\log v$, since at zero the
function and all its logarithmic derivatives are $O(\sqrt v)$.
After inversion the outside weight is
\begin{equation}\label{eq:outside}
       \prod_h W_h(y_h)\widetilde G_h(t_h)Y^{s_h-t_h}.
\end{equation}
Each power of $Y$ has absolute value at most $e^C$.
The remaining series has powers $d^{-1/2-s_h+t_h}$ and
$j^{-1/2-t_h}$, and a factor $a^{-s_h}/\vp(a)$ for
$a\mid\rad(q)$.

\subsect{The local factor}
For $p\nmid q$, let $z$ be uniform on the unit circle.
The series for the multiplicative diagonal has Euler factor
\begin{equation}\label{eq:Euler}
 E_p=\mathbb E_z\prod_h
  \frac{1+p^{-s_h}/(p-1)
         -\dfrac{p}{p-1}z^{\epsilon_h}p^{-1/2-s_h+t_h}}
       {1-z^{-\epsilon_h}p^{-1/2-t_h}}.
\end{equation}
In each reduced fraction the prime either occurs once in
the numerator or has any nonnegative exponent in the
denominator. Summing these alternatives and putting them
over a common denominator gives \eqref{eq:Euler}.
For $p\mid q$, only the $a$ variable contributes, giving
$E_p=\prod_h(1+p^{-s_h}/(p-1))$.
Away from $q$ every nonconstant term that survives the
expectation uses at least two prime occurrences and has size
$O_k(p^{-1-2/H})$ after summing at the prime. Here each
numerator and each denominator occurrence has a factor
of modulus $p^{-1/2-1/H}$, and the number of terms of
a given degree is polynomial in the degree for fixed $k$.
Thus the diagonal series is absolutely convergent on the
indicated lines for each fixed $H$. To justify inversion one can first restrict the sums
over $d,j$ in the expanded diagonal to finite ranges and then
use this absolute majorant under the integrals.

Set
\begin{equation}\label{eq:Z}
  \cZ=
   \frac{\displaystyle\prod_{h\in I_+,\,j\in I_-}
       \zeta(1+s_h+s_j-t_h-t_j)\zeta(1+t_h+t_j)}
        {\displaystyle\prod_{\substack{h\ne j\\
                      \epsilon_h=\epsilon_j}}\zeta(1+s_h-t_h+t_j)},
  \qquad R=\prod_p\frac{E_p}{\cZ_p},
\end{equation}
where $\cZ_p$ is the corresponding local factor.
Thus $\cD$ is the integral of \eqref{eq:outside} times $\cZ R$.
To verify the extraction, pair two occurrences of a prime
outside $q$. Two numerators or two denominators need opposite
signs. A numerator and a denominator need equal signs and
distinct indices because the fractions are reduced. The latter
pair carries a minus sign. These are precisely the first-order
terms in \eqref{eq:Z}, up to replacing $p/(p-1)$ by one.
The remaining terms have degree at least four, since the total
number of prime occurrences has to be even. Their sum is
$O_k(p^{-2})$ by a geometric series with polynomial multiplicities.
Consequently
\begin{equation}\label{eq:Rb}
   E_p/\cZ_p=
     \begin{cases}1+O_k(p^{-2})&p\nmid q,\\
                   1+O_k(p^{-1})&p\mid q.
     \end{cases}
\end{equation}

\subsect{What happens at a pairing}
Consider a bijection $\pi:I_+\to I_-$ and the points
\begin{equation}\label{eq:surface}
       s_h=0\ \text{for all }h,\qquad
       t_h=i x_h,\quad t_{\pi(h)}=-i x_h \quad(h\in I_+).
\end{equation}
At such a point the factor indexed by $h\in I_+$ inside
\eqref{eq:Euler} is
\[
       \frac p{p-1}\frac{1-zp^{-1/2+i x_h}}
                            {1-\overline z p^{-1/2-i x_h}}.
\]
The paired factor inverts the quotient. Thus
$E_p=(1-p^{-1})^{-2k}$, also for $p\mid q$.
In $\cZ_p$ the factors outside the pairs cancel, leaving the
same value. This identity at every prime will give the constant
in the moment even if $q$ has many small prime factors.

More precisely, we have
\begin{equation}\label{eq:Rlimit}
   |R|\ll_k(1+\log L)^{O_k(1)},\qquad R=1+o(1)
      \quad\text{if }\max_h|s_h|+
              \max_{h\in I_+}|t_h+t_{\pi(h)}|\ll H^{-3/4}.
\end{equation}
We give the elementary estimates for the primes dividing
$q$, where the error in \eqref{eq:Rb} is larger.
Put $n=\lceil L\rceil$. Counting multiples of $p$ in $n!$
and using $p\mid q$ gives
\[
  \prod_{p\mid q}p^{\lfloor n/p\rfloor+1}\mid n!\,q,
  \qquad
  \sum_{p\mid q}\frac{\log p}{p}
  \le \frac{\log(n!)+\log q}{n}\le\log n+1.
\]
For $p\le t$ the same argument with $(\lfloor t\rfloor!)^2$
in place of $n!\,q$ bounds $\sum_{p\le t}(\log p)/p$ by
$2\log t$. Partial summation up to $L$ then gives
$\sum_{p\le L}1/p\ll 1+\log\log L$. The primes above $L$
dividing $q$ contribute $O(1)$ to the reciprocal sum by
the first display. This proves the global bound
in \eqref{eq:Rlimit} by \eqref{eq:Rb}.

For the limit, \eqref{eq:Rb} reduces the factors away from
$q$ to a fixed finite set of primes up to an arbitrarily
small uniform error. For fixed primes use continuity uniformly in
the phases. At primes dividing $q$, move from
\eqref{eq:surface} with $x_h=u_h$ along the straight segment.
The change of the local quotient is $O_k(H^{-3/4}\log p/p)$
by differentiation. The real parts of the zeta arguments
stay at least one throughout. The sum of these changes is
$O_k(H^{-3/4}(1+\log L))=o(1)$ by the factorial estimate
and $H\ge L^\lambda$. This proves \eqref{eq:Rlimit}.

%% file: matching.tex
\section{Extracting the leading pairings}\label{sec:matching}

The remaining integral has overlapping poles. We show that
its leading mass comes from the $k!$ pairings
\eqref{eq:surface}. Both the factors in the denominator of
\eqref{eq:Z} and the restriction to reduced fractions in
\eqref{eq:polyF} are important here.

\subsect{A bound near collisions}
Put $[u]=H^{-1}+|u|$. On $\Re z=1+2/H$ we use
\[
  |\zeta(z)|\ll (1+|\Im z|)^A/[\Im z],\qquad
  |1/\zeta(z)|\ll(1+|\Im z|)^A[\Im z]
\]
for an absolute $A$. These follow from the simple pole at one
and the classical bounds on and to the right of the one-line
away from the pole \cite[Chapter 5]{IK}.
Since $[u+v]/[u]\le1+H|v|$, displacements by imaginary
parts of the $s_h$ cost only polynomials in the $y_h$.
The transforms in \eqref{eq:outside} absorb all these
polynomials. The remaining majorant for the poles and zeros
of \eqref{eq:Z} is the square of the left side in
\begin{equation}\label{eq:match}
    \frac{\prod_{h<j,\ \epsilon_h=\epsilon_j}[u_h-u_j]}
         {\prod_{h\in I_+,\,j\in I_-}[u_h+u_j]}
        \ll_k \max_{\pi:I_+\to I_-\ {\rm bijective}}
                    \prod_{h\in I_+}[u_h+u_{\pi(h)}]^{-1}.
\end{equation}
For a proof take an opposite-sign pair $h,j$ minimising
$|u_h+u_j|$. For each other $h'$ of the same sign as $h$,
$[u_h-u_{h'}]\le 2[u_{h'}+u_j]$. There is an identical
bound for the partners of $j$. Remove the pair and repeat.
This proves \eqref{eq:match} even at coincidences.

We can use \eqref{eq:match} without choosing between tied
maximisers. Give each bijection the weight
\[
   \rho_\pi=\frac{D_\pi}{\sum_\tau D_\tau},
     \qquad D_\pi=\prod_{h\in I_+}[u_h+u_{\pi(h)}]^{-2}.
\]
The weights add to one and
$\rho_\pi\max_\tau D_\tau\le D_\pi$. In the term with
weight $\rho_\pi$ set
\[
           u_h=x_h,\qquad
           u_{\pi(h)}=-x_h+z_h/H \qquad(h\in I_+).
\]
The Jacobian is $H^{-k}$. Dividing $\cD$ by $H^k$ and using
\eqref{eq:match}, the integrand in these variables, including
the Jacobian, is bounded by a constant times
\begin{equation}\label{eq:dominated}
        |R|\prod_{h=1}^{2k}(1+|y_h|)^{-3}
            \prod_{h\in I_+}(1+|x_h|)^{-3}(1+|z_h|)^{-2}.
\end{equation}
By the first bound of \eqref{eq:Rlimit} the region with any
$|y_h|$ or $|z_h|$ larger than $H^{1/4}$ contributes $o(1)$.
On the rest we have $R=1+o(1)$ uniformly, leaving an integrable
majorant independent of $X$.

For fixed pairwise distinct $x_h$ and fixed remaining variables,
we have $\rho_\pi\to1$ in these coordinates. Indeed
$D_\pi$ has order $H^{2k}$ and for $\tau\ne\pi$ at
least one factor in $D_\tau$ remains bounded. Off the prescribed pairs the zeta
arguments tend to points $1+i(x_h-x_{h'})$, $h\ne h'$,
and the corresponding factors cancel in the limit.
The simple poles within pairs give
\begin{equation}\label{eq:limitZ}
          H^{-2k}\cZ\longrightarrow
          \prod_{h\in I_+}
          \frac{1}{(2+i z_h)(2+i(y_h+y_{\pi(h)}-z_h))}.
\end{equation}
The exceptional coincidences among the $x_h$ form a null set.
The factor $Y^{s_h-t_h}$ in \eqref{eq:outside} can depend on
the parameters even after this change of variables. To avoid
taking a subsequence we compare two integrals with exactly
the same outside weight.

\Needspace{9\baselineskip}
\subsect{The integral of one pair}
In the term with weight $\rho_\pi$ we may replace
$\rho_\pi\cZ R$ by
\[
   \prod_{h\in I_+}
   \frac{1}{(t_h+t_{\pi(h)})
              (s_h+s_{\pi(h)}-t_h-t_{\pi(h)})}
\]
over the whole domain, at a cost of $o(1)$ in $\cD/H^k$.
Indeed after multiplication by $H^{-2k}$ this product
equals the right side of \eqref{eq:limitZ}. The difference
with the original factor therefore tends to zero almost
everywhere in the new coordinates. With the outside weight
the replacement satisfies \eqref{eq:dominated} with $|R|$
replaced by one, by the same displacement estimate as above.
The tail bound and dominated convergence on the remaining
range justify the comparison.

The new integral factors over the pairs. For $j=\pi(h)$
write the two reciprocals for $(h,j)$ as
\[
  \int_{d,r>0}
     e^{-(s_h+s_j-t_h-t_j)d-(t_h+t_j)r}\dd d\dd r .
\]
Here $d,r$ are real integration variables. Both coefficients
in the exponent have real part $2/H$ before the minus sign,
so rapid decay of the transforms justifies Fubini at fixed
$H$. After reversing the signs of $y_j,u_j$ the two
frequency integrals are conjugates. For $s=(2+iy)/H$ and
$t=1/H+iu$, inversion in the first integral gives
\[
 \iint_{\R^2} W_h(y)\widetilde G_h(t)
      e^{-(s-t)(d-\log Y)-tr}\frac{\dd y\dd u}{(2\pi)^2}
  =w\left(\frac{d-\log Y}{H}\right)G(Ye^{r-d}).
\]
Putting $d=\log Y+Ha$ and $v=e^{r-Ha}$, we obtain the
following exact value for one pair after division by $H$,
\[
  \int_\R |w(a)|^2
       \int_{e^{-Ha}}^\infty |G_\sigma(v)|^2\dd v\dd a
     \ \longrightarrow\ \norm w_2^2\norm\Phi_2^2 .
\]
The lower endpoint for $d$ imposes no further restriction
because $Y\ge1$ and $w$ vanishes for $a\le0$. The limit
follows by \eqref{eq:planch} and dominated convergence.

Each bijection therefore contributes
$(\norm w_2^2\norm\Phi_2^2)^k$ to the limit of $\cD/H^k$.
The sum over the $k!$ bijections and \eqref{eq:exactdiag}
prove Proposition~\ref{pr:gauss}. Together with the mixed
estimate, this completes the proof of the fractional moment
bounds.

%% file: references.tex
\Needspace{9\baselineskip}
\phantomsection\label{sec:formal}
\subsect{Formal proofs and their scope}
The \href{https://github.com/Vulkin-prog/prime-variance-lean/tree/ee507c1dca1c2d8ad825ade691d9069d1abea1ce}{Lean development at \texttt{ee507c1dca1c}}
uses Lean and Mathlib 4.37.1. The
\href{https://github.com/Vulkin-prog/prime-variance-lean/blob/ee507c1dca1c2d8ad825ade691d9069d1abea1ce/docs/proof-map.md}{statement map}
gives the ranges and conventions for all 21 declarations in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000089&version=1}{\texttt{PALOMAR-2026-12-22-000089}, version~1}.
It follows the numbering of the first edition. The proofs
include the fifteen numbered results of that edition
and \eqref{eq:zeros}. The two direct exceptional estimates
in Theorem~\ref{th:except} and Proposition~\ref{pr:mean}
are proved there with $F(v)$ by a four-thirds moment.
The formal proof of \texttt{nearThreshold} has exponent
$1/6+\xi$. The separate \texttt{improvedRate} implies
Corollary~\ref{cor:near} as stated here, using nonvanishing.
The direct proof with exponent $\xi$, the two
\hyperref[sec:joint]{refinements} by moments and the
maximal estimate \eqref{eq:eight} are additional arguments
in this paper. They are outside those formal proofs.

\Needspace{6\baselineskip}
The separate supplement \texttt{SevenProducts.lean}
uses Lean 4.35.0. It proves the combinatorial statement
about the two capacities in Section~\ref{sec:density},
including the multiplicities of the labelled factors.
The Python supplement checks finite convolution identities,
examples of the groupings and the algebra of the exponents.
These checks do not verify the analytic estimates for
character sums.

For the product cutoff
Lean partitions the finite sum into rectangles, while the
proof in Section~\ref{sec:density} uses Perron inversion. For
Theorem~\ref{th:short} the text uses
\cite[Corollary 1.3]{GM}. Lean derives the prime count from
nonvanishing of $\zeta(s)$ for $\Re s>1/2$ away from its
pole, using the conductor one case of \texttt{New.grh}
\cite{Alpoge} and code
adapted from R.~Banthia's work on prime sums in progressions
via V.~Vojdanovski's
\href{https://github.com/Vlado-V/ordinary-chowla/tree/eb022d3b81880c295389e55757edebb56e03eb8d}{ordinary Chowla project}.
The proof of \eqref{eq:zeros} uses the explicit formula
of \cite{Zeta23}. The development includes
proofs of both the explicit formula and the nonvanishing
theorem. The latter is also the extra input for
\texttt{smallerSet}, \texttt{improvedRate} and an extension
to intervals with varying starting point.

The \href{https://github.com/Vulkin-prog/prime-variance-lean/tree/56f45404b03f20bde20119cd3e48d9e2aab9fdfb/ProofNotes}{supplementary proofs at \texttt{56f45404b03f}}
are separate from the 21 declarations. The proof of the
bound with exponent $E(v)$ there uses a smooth cutoff to
derive \eqref{eq:slice} from \eqref{eq:density} for primitive
nonprincipal characters.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews. It also
developed and checked the Lean proofs, adapted earlier code,
found refinements and revised the exposition. The formal checks
apply to the Lean statements. No claim is made of independent
human verification of the proofs or of the correspondence
between the written and formal statements.

%% file: modulus-v2.bbl
\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{1pt}

\bibitem{Alpoge}
L.~Alp\"oge and Anthropic, PBC,
\emph{GRH: a Lean 4 proof of the Generalized Riemann Hypothesis for
Dirichlet $L$-functions}, readable edition by Anthropic of
Alp\"oge's Lean proof (2026).
\href{https://github.com/Goldbach-Proofs/binary-goldbach-chowla/tree/ed8973cdab5372e520a9be0f301d96791eddc615/Migrated/lsernau/grh-lean/grh_show_term/src}{Source used here, revision \texttt{ed8973cdab53}},
\texttt{New.grh} in \texttt{New/Reduction/OneSidedBound.lean}.
See also \href{https://alpo.ge/remark.pdf}{Alp\"oge's account of the work with Claude}.

\bibitem{BF}
R.~de la Bret\`eche and D.~Fiorilli, \emph{Moments of moments of primes
in arithmetic progressions}, Proc. Lond. Math. Soc. (3)
\textbf{127} (2023), 165--220. \doi{10.1112/plms.12542}.
Cited version \arp{2010.05944v2}.

\bibitem{BST}
T.~Browning, E.~Sofos and J.~Ter\"av\"ainen,
\emph{Bateman--Horn, polynomial Chowla and the Hasse principle
with probability 1}, J. Reine Angew. Math. \textbf{840}
(2026), 237--301. \doi{10.1515/crelle-2026-0062}.
Cited version \arp{2212.10373v2}.

\bibitem{CZ}
C.~C.~Corrigan and L.~Zhao, \emph{Zero density theorems for families
of Dirichlet $L$-functions}, Bull. Aust. Math. Soc.
\textbf{108} (2023), 224--235.
\doi{10.1017/S0004972722001617}. Cited version \arp{2211.00260v1}.

\bibitem{Fiorilli}
D.~Fiorilli, \emph{The distribution of the variance of primes in
arithmetic progressions}, Int. Math. Res. Not. IMRN
\textbf{2015} (2015), 4421--4448. \doi{10.1093/imrn/rnu074}.
Cited version \arp{1301.5663v2}.

\bibitem{FM}
D.~Fiorilli and G.~Martin, \emph{Disproving Hooley's conjecture},
J. Eur. Math. Soc. \textbf{25} (2023), 4791--4812.
\doi{10.4171/JEMS/1291}. Preprint as
\emph{A disproof of Hooley's conjecture}, \arp{2008.05837v1}.

\bibitem{FG96}
J.~B.~Friedlander and D.~A.~Goldston, \emph{Variance of distribution
of primes in residue classes}, Q. J. Math. \textbf{47} (1996),
313--336. \doi{10.1093/qmath/47.3.313}.

\bibitem{FG99}
J.~B.~Friedlander and D.~A.~Goldston, \emph{Note on a variance in
the distribution of primes}, in \emph{Number Theory in Progress},
vol.~2, de Gruyter, Berlin, 1999, 841--848.
\doi{10.1515/9783110285581.841}.

\bibitem{GY}
D.~A.~Goldston and C.~Y.~Y{\i}ld{\i}r{\i}m, \emph{Primes in short
segments of arithmetic progressions}, Canad. J. Math.
\textbf{50} (1998), 563--580. \doi{10.4153/CJM-1998-031-9}.

\bibitem{GM}
L.~Guth and J.~Maynard, \emph{New large value estimates for Dirichlet
polynomials}, Ann. of Math. \textbf{203} (2026), 623--675.
\doi{10.4007/annals.2026.203.2.6}. Cited version \arp{2405.20552v2}.

\bibitem{Harman}
G.~Harman, \emph{The Montgomery--Hooley theorem in short intervals},
Mathematika \textbf{59} (2013), 129--139.
\doi{10.1112/S0025579312001052}.

\bibitem{HS}
A.~J.~Harper and K.~Soundararajan, \emph{Lower bounds for the
variance of sequences in arithmetic progressions: primes and
divisor functions}, Q. J. Math. \textbf{68} (2017), 97--123.
\doi{10.1093/qmath/haw005}. Cited version \arp{1602.01984v1}.

\bibitem{Hayani}
M.~Hayani, \emph{Disproving a weaker form of Hooley's conjecture},
Bull. Sci. Math. \textbf{199} (2025), 103582.
\doi{10.1016/j.bulsci.2025.103582}. Cited version \arp{2407.01045v1}.

\bibitem{HBid}
D.~R.~Heath-Brown, \emph{Prime numbers in short intervals and a
generalized Vaughan identity}, Canad. J. Math.
\textbf{34} (1982), 1365--1377. \doi{10.4153/CJM-1982-095-9}.

\bibitem{H12}
C.~Hooley, \emph{On the Barban--Davenport--Halberstam theorem: XII},
in \emph{Number Theory in Progress}, vol.~2, de Gruyter, Berlin,
1999, 893--910. \doi{10.1515/9783110285581.893}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{KC}
C.~Karalis and R.~Cleveland, \emph{One residue class for almost
all moduli up to $x^{1-\varepsilon}$, and the prime factors of
$N-p$}, version 2, 2026. \doi{10.5281/zenodo.24891561}.

\bibitem{Knafo}
E.~Knafo, \emph{Effective lower bound for the variance of
distribution of primes in arithmetic progressions},
Int. J. Number Theory \textbf{4} (2008), 45--56.
\doi{10.1142/S1793042108001213}.

\bibitem{LPZ}
A.~Languasco, A.~Perelli and A.~Zaccagnini,
\emph{On the Montgomery--Hooley theorem in short intervals},
Mathematika \textbf{56} (2010), 231--243.
\doi{10.1112/S0025579310000628}.

\bibitem{Leung}
S.-K.~Leung, \emph{Moments of primes in progressions to a large
modulus}, Forum Math. \textbf{38} (2026), 555--574.
\doi{10.1515/forum-2024-0292}. Cited version \arp{2402.07941v2}.

\bibitem{Liu}
T.~Z.~Liu, \emph{Pair correlation of $L$-zeros and Hooley's conjecture},
\href{https://hexagonmath.org/2611.00509v1}{Hexagon 2611.00509v1},
2026.

\bibitem{MVLarge}
H.~L.~Montgomery and R.~C.~Vaughan, \emph{The large sieve},
Mathematika \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Window}
B.~Pouly, \emph{A criterion for the Elliott--Halberstam conjecture
using Dirichlet zeros in a common window}, 2026.
\doi{10.5281/zenodo.25484619}.
Cited version \href{https://hexagonmath.org/2612.05418v1}{Hexagon 2612.05418v1}.

\bibitem{QuotientLaw}
B.~Pouly, \emph{Prime counts in a fixed residue class and the
factorization of the quotient}, preprint, 2026.
\doi{10.5281/zenodo.25522634}.

\bibitem{VaughanVariance}
R.~C.~Vaughan, \emph{On a variance associated with the distribution
of primes in arithmetic progressions}, Proc. Lond. Math. Soc. (3)
\textbf{82} (2001), 533--553. \doi{10.1112/plms/82.3.533}.

\bibitem{VaughanSurvey}
R.~C.~Vaughan, \emph{The generalized Montgomery--Hooley formula:
a survey}, 2026. \arp{2605.18996v1}.

\bibitem{Walker}
A.~Walker, \emph{Correlations of sieve weights and distributions
of zeros}, Int. J. Number Theory \textbf{19} (2023), 139--167.
\doi{10.1142/S1793042123500069}. Cited version \arp{2101.04418v2}.

\bibitem{Zeta23}
Anthropic, PBC, \emph{Zeta23}, Lean formalization (2026),
\href{https://github.com/anthropics/formal-math/tree/6bb031d7ecd6f25331359cd20e5d4333f389da9b/zeta23}{revision \texttt{6bb031d7ecd6}}.
We use \texttt{Zeta23.ThmE.EF\_lit\_chi\_L}
through J.~C.~R.~S.~Kerr's
\href{https://github.com/QuantQJ/palomar-lfunction-gaussian/tree/73b9ecfb367dcd9c69871c92d18b116e121663e8/Zeta23}{port at \texttt{73b9ecfb367d}},
with the changes listed in the formalization of this paper.

\end{thebibliography}
\endgroup
